\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\usepackage{tikz}
\newcommand{\rev}{16a0d6d0069361ed948ad984a9ac72a3771d7ed6b41ae54a02a1845d6d3953d0}
\newcommand{\revB}{07654e6e0fb1fe09365571f003cbaa5793bcdecd4482f03880a5ccede71bbe09}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Fp}[1]{\mathbb F_{#1}}
\newcommand{\Fin}[1]{\mathrm{Fin}\,#1}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ceilN}[1]{\lceil #1\rceil_{\N}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\red}{red}
\DeclareMathOperator{\Frac}{Frac}
\newcommand{\kdim}{\operatorname{dim}_{\mathrm{Kr}}}
\DeclareMathOperator{\pad}{pad}
\DeclareMathOperator{\mc}{mc}
\newcommand{\Mat}[2]{M_{#1}(#2)}
\newcommand{\GL}[2]{GL_{#1}(#2)}
\newcommand{\SL}[2]{SL_{#1}(#2)}
\newcommand{\comm}[2]{[#1,#2]}
\newcommand{\pd}[2]{\mathrm d(#1,#2)}
\newcommand{\cD}{\mathsf D}
\newcommand{\cJ}{\mathsf J}
\newcommand{\cH}{\mathsf H}
\newcommand{\Gam}{\Gamma}
\newcommand{\GamI}{\Gamma_{\mathrm I}}
\newcommand{\ex}[2]{e_{#1}(#2)}
\newcommand{\sd}[2]{\Delta(#1,#2)}
\newcommand{\hs}[1]{\lVert #1\rVert_2^2}
\newcommand{\rep}[2]{#1^{(#2)}}
\newcommand{\VI}[1]{V_{#1}}
\newcommand{\Pb}[1]{P_{#1}}
\newcommand{\mnr}[3]{\mu_{#2,#3}(#1)}
\newcommand{\hgt}[1]{h(#1)}
\newcommand{\Gr}[1]{G(#1)}
\newcommand{\Lx}{L_x}
\newcommand{\Ly}{L_y}
\newcommand{\FreeAlg}[2]{#1\langle x_0,\dots,x_{#2-1}\rangle}
\newcommand{\FreeGrp}[1]{\mathbf F(#1)}
\newcommand{\pres}[2]{\langle #1\mid #2\rangle}
\newcommand{\Obs}[2]{\mathcal O(#1,#2)}
\newcommand{\Pl}[1]{\mathbb P^2(\mathbb F_{#1})}

\title{Rank Instability of Almost Commuting Triples}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Rank instability of almost commuting triples}

\hypersetup{
  pdftitle={Rank Instability of Almost Commuting Triples},
  pdfauthor={Yifeng Li},
  pdfsubject={For square matrices A, B of sizes n and n' over a field let d(A,B) be the rank of A - B after zero extension to size max(n,n'); for every odd prime p, with m = p\textasciicircum 2 + p and N = 11(p-1)m, there are T, X, Y in GL\_N(Q), T diagonal with each of 1, ..., p-1 occurring 11m times, (X-I)\textasciicircum 5 = (Y-I)\textasciicircum 5 = 0, [X,Y] = [T,Y] = 0 and rank [T,X] = 2m, such that over every field of characteristic zero all T', X', Y' of any common size with [T',X'] = [T',Y'] = 0 satisfy max(d(T,T'), d(X,X'), d(Y,Y')) >= N/(644 10\textasciicircum 13); hence over every field of characteristic zero, for k >= 3 and every delta > 0, some k invertible matrices of a size n > 0 with commutator ranks below delta n are at distance at least n/(644 10\textasciicircum 13), in some coordinate, from every commuting k-tuple of any size; over every field of characteristic zero, for k >= 3 and every finite presentation of Z\textasciicircum k there is epsilon > 0 such that for every delta > 0 some invertible assignment of a size n > 0 has all relator ranks below delta n and, for every exact invertible assignment of any common size, a generator at distance at least epsilon n; with arbitrary matrices and epsilon depending on the presentation, the same holds for every finite presentation of a polynomial ring in at least three variables over a field of characteristic zero and, over C, of every finitely generated commutative algebra of Krull dimension at least three; for every delta > 0 and every large K there are a permutation matrix T and 0/1 matrices X, Y in M\_K(Z), totally unimodular with their inverses with at most eleven nonzero entries per row and column, (X-I)\textasciicircum 5 = (Y-I)\textasciicircum 5 = 0, [X,Y] = [T,Y] = 0, rank [T,X] <= delta K, such that over every field of characteristic zero all T', X', Y' of any common size with [T',X'] = [T',Y'] = 0 satisfy max(d(T,T'), d(X,X'), d(Y,Y')) >= K/(31 10\textasciicircum 16); for each tuple length and every epsilon > 0 there is delta > 0 such that invertible tuples over number fields with commutator ranks at most delta n and graph heights at most ((1/2) log 2 + delta) n admit commuting invertible monomial repairs of the same size within rank epsilon n; for length at least three and all tau, delta > 0 there are, for arbitrarily large n, totally unimodular tuples in GL\_n(Z) with commutator ranks at most delta n and graph heights over Q at most ((1/2) log 2 + tau) n at distance at least min(1, 2 tau/log(3/2)) n/(134 10\textasciicircum 15), in some coordinate, from every commuting tuple of any size over a field of characteristic zero},
  pdfkeywords={rank stability, almost commuting matrices, flexible stability, group presentations, commutative algebras, totally unimodular matrices, dimension expanders, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For square matrices $A,B$ of sizes $n$ and $n'$ over a field, let $\pd AB$ be the rank of
$A-B$ after zero extension to size $\max(n,n')$. For every odd prime $p$, with $m=p^2+p$ and
$N=11(p-1)m$, we construct $T,X,Y\in\GL N\Q$ with $T$ diagonal, each of $1,\dots,p-1$ occurring
$11m$ times on its diagonal, $(X-I)^5=(Y-I)^5=0$, $\comm XY=\comm TY=0$ and $\rk\comm TX=2m$,
such that over every field of characteristic zero all $T',X',Y'$ of any common size with
$\comm{T'}{X'}=\comm{T'}{Y'}=0$ satisfy $\max\{\pd T{T'},\pd X{X'},\pd Y{Y'}\}\ge
N/(644\cdot10^{13})$. Hence over every field of characteristic zero, for $k\ge3$ and every
$\delta>0$, some $k$ invertible matrices of a size $n>0$ with commutator ranks below $\delta n$ are
at distance at least $n/(644\cdot10^{13})$, in some coordinate, from every commuting $k$-tuple of
any size. Over every field of characteristic zero, for $k\ge3$ and every finite presentation of
$\Z^k$ there is $\varepsilon>0$ such that
for every $\delta>0$ some invertible assignment of a size $n>0$ has all relator ranks below
$\delta n$ and, for every exact invertible assignment of any common size, there is a generator on
which the distance is at least $\varepsilon n$. With arbitrary matrices and $\varepsilon$
depending on the presentation, the same holds for every finite presentation of a polynomial ring in
at least three variables over a field of characteristic zero and, over $\C$, of every finitely generated commutative algebra of Krull
dimension at least three. For every $\delta>0$ we also construct integral examples of every sufficiently large
size $K$, with a permutation matrix $T$ and two $0/1$ matrices $X,Y$ with $(X-I)^5=(Y-I)^5=0$,
$\comm XY=\comm TY=0$ and $\rk\comm TX\le\delta K$; the three matrices
and their inverses are totally unimodular with at most eleven nonzero entries in each row and
column, and over every field of characteristic zero all $T',X',Y'$ of any common size with
$\comm{T'}{X'}=\comm{T'}{Y'}=0$ satisfy $\max\{\pd T{T'},\pd X{X'},\pd Y{Y'}\}\ge K/(31\cdot10^{16})$. For each tuple length and every $\varepsilon>0$ there is $\delta>0$ such
that invertible tuples over number fields with commutator ranks at most $\delta n$ and graph heights
at most $(\frac12\log2+\delta)n$ admit commuting invertible monomial repairs of the same size
within rank $\varepsilon n$. For length at least three and all $\tau,\delta>0$ there are,
for arbitrarily large $n$, totally unimodular tuples in $\GL n\Z$ with commutator ranks at most
$\delta n$ and graph heights over $\Q$ at most $(\frac12\log2+\tau)n$ that are at distance at least
$\min(1,2\tau/\log(3/2))\,n/(134\cdot10^{15})$, in some coordinate, from every commuting tuple
of any size over a field of characteristic zero. Every numbered statement of this paper is formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

For $A\in\Mat nF$ and $B\in\Mat{n'}F$ over a field $F$ let $\pd AB$ be the rank of $A-B$ after both
are extended by zeros to size $\max(n,n')$ (\cref{def:pad}). Almost commuting pairs are close to
commuting pairs: for every $\varepsilon>0$ there is $\delta>0$ such that for every field $F$, every
$n$ and all $A,B\in\Mat nF$ with $\rk\comm AB<\delta n$ there are commuting $A',B'\in\Mat nF$ with
$\rk(A-A')<\varepsilon n$ and $\rk(B-B')<\varepsilon n$, invertible where $A,B$ are
\cite[Theorem~1.1, p.~2]{LiPairs}; we call this the pair theorem. Ganz proves it with weak inequalities \cite[Theorem~A, p.~3]{Ganz26} and describes the obstruction to extending his argument to three variables, which involves two commuting nilpotent directions \cite[Section~17.2, p.~54]{Ganz26}. Arzhantseva asks whether almost commuting invertible matrices
are close in normalised rank to commuting invertible ones, with no number of matrices fixed
\cite[Question~2, p.~1035]{Arzhantseva24}. Elek and Grabowski prove that complex tuples of any length whose members are unitary or self-adjoint are close in normalised rank to commuting tuples \cite[Theorem~1, p.~2]{EG21} and ask for a
counterexample with arbitrary invertible matrices \cite[Remark~2, p.~3]{EG21}. Bauer, Blachar and
Greenfeld record the question for $\Z^k$ without spectral restrictions
\cite[Section~1.1, p.~3]{BBG25}, and Bachner that for finite-dimensional abelian complex Lie
algebras \cite[Section~1, p.~4]{BachnerLie}.

We give a counterexample with three matrices over every field of characteristic zero, in which one
commutator is defective and the repair has to satisfy only two equations. Put $\cD=644\cdot10^{13}$.

\needspace{16\baselineskip}
\begin{theorem}\label{thm:rational}
Let $p$ be an odd prime, $m=p^2+p$ and $N=11(p-1)m$. There are units $T,X,Y\in\Mat N\Q$ such that
$T$ is diagonal, every diagonal entry of $T$ lies in $\{1,\dots,p-1\}$ and each $i\in\{1,\dots,p-1\}$
occurs exactly $11m$ times on the diagonal of $T$,
\[
(X-I)^5=(Y-I)^5=0,\qquad XY=YX,\qquad TY=YT,\qquad \rk\comm TX=2m,
\]
and such that for every field $F$ of characteristic zero, every $n'\in\N$ and all
$T',X',Y'\in\Mat{n'}F$ with $T'X'=X'T'$ and $T'Y'=Y'T'$, with $T,X,Y$ mapped into $\Mat NF$ by
$\Q\to F$,
\[
\max\{\pd T{T'},\pd X{X'},\pd Y{Y'}\}\ge N/\cD .
\]
\end{theorem}

Here $\rk\comm TX/N=2/(11(p-1))$ tends to zero, while every repair, of any size and with $X',Y'$ not
required to commute, moves some matrix by at least $N/\cD$. In the operator norm, Davidson gives self-adjoint and normal pairs that are not close to commuting pairs with self-adjoint first entry, and notes that their real and imaginary parts give a Hermitian triple with the same two commutations \cite[p.~222 and Theorem~2.3, p.~225]{Davidson85}.

Adding identity matrices gives \cref{cor:abelian-lie}(a): over every field of characteristic zero, for $k\ge3$ and $\delta>0$ there are
invertible $A_0,\dots,A_{k-1}$ of a size $n>0$ with commutator ranks below $\delta n$ at distance at
least $n/\cD$, in some coordinate, from every commuting $k$-tuple of any size. This is the counterexample asked for by Elek and Grabowski, even against comparisons that are not invertible
or have another size, a negative answer to the question of Arzhantseva for $k\ge3$ matrices, and
one to that of Bachner in dimension at least three, for bases and, by \cref{cor:abelian-lie}(b), for
linear maps. Over a field of characteristic zero, same-size repair of $k$ almost commuting matrices, the same with invertible inputs and outputs, and repair of $k$ almost commuting invertible matrices by commuting matrices of any size each holds if and only if $k\le2$; for $k\le2$ this follows from the pair theorem (\cref{cor:abelian-lie}(c)).

The triple also settles every finite presentation $\pres S{\mathcal R}$ of $\Z^k$ with $k\ge3$. For a field $F$ of characteristic zero there is $\varepsilon>0$ such that for every $\delta>0$ there are $n>0$ and $A\colon S\to\GL nF$ with $\rk(w(A)-I)<\delta n$ for every $w\in\mathcal R$, where $w(A)$ is the image of $w$ under the homomorphism extending $A$, such that for every $n'$ and every $B\colon S\to\GL{n'}F$ with $w(B)=I$ for every $w\in\mathcal R$ there is a generator $s\in S$ with $\pd{A_s}{B_s}\ge\varepsilon n$ (\cref{thm:presentation}). Bauer,
Blachar and Greenfeld define rank stability of a finite presentation by exact repairs of some size
$n'\ge1$ compared after zero extension \cite[Definition~6.1, p.~14]{BBG25}, so
\cref{thm:presentation}, which allows every $n'$, answers their question for $\Z^k$ negatively for
$k\ge3$ in characteristic zero. Only the relators are tested; \cref{sec:groups} compares the uniform
test over all pairs of group elements, and treats the relations $u_iv_i=v_iu_i=1$ and all commutators in the same way.

For a presentation $\phi\colon\FreeAlg Fg\to R$ with relations $P_0,\dots,P_{r-1}$,
\cref{thm:algebra} separates almost solutions, with $\rk P_j(A)<\delta n$, from exact solutions of
any size by $\varepsilon n$, with $\varepsilon$ depending on the presentation, in two cases: (1) the polynomial ring in $k\ge3$ variables over any
field of characteristic zero; (2) small finitely generated commutative $\C$-algebras of Krull dimension at
least three.

\Cref{thm:integer} gives integral examples of every sufficiently large size: for every $\delta>0$ and every large $K$ there are a
permutation matrix $T$ and matrices $X,Y$ with entries in $\{0,1\}$ in $\Mat K\Z$ with $(X-I)^5=(Y-I)^5=0$, $XY=YX$, $TY=YT$ and $\rk\comm TX\le\delta K$. These three matrices and their
inverses are totally unimodular with at most eleven nonzero entries in each row and column, and the separation persists against arbitrary comparisons $T',X',Y'$ of any common size over fields of characteristic zero satisfying just $T'X'=X'T'$ and $T'Y'=Y'T'$: one of the three distances is at least $K/\cJ$, $\cJ=31\cdot10^{16}$.

On the positive side (\cref{sec:repair}), \cref{thm:monomial} repairs almost commuting tuples whose
coordinates are each near a monomial matrix, or of nearly full rank with few nonzero minors, by
commuting tuples of invertible monomial matrices of the same size. By \cref{thm:height}, graph
height (\cref{def:minors}) $\frac12\log2$ per unit of size is a threshold for invertible tuples of length at least three over number fields.
For each tuple length $r\ge1$ and every $\varepsilon>0$ there is $\delta>0$ such that invertible $C_1,\dots,C_r\in\Mat KF$ over a number field $F$ with commutator ranks at most $\delta K$ and
heights at most $(\frac12\log2+\delta)K$ have commuting invertible monomial $C'_1,\dots,C'_r\in\Mat KF$ with $\rk(C_i-C'_i)\le\varepsilon K$ for every $i$. For
length $r\ge3$, every fixed excess $\tau>0$ above this height permits examples separated by a positive fraction of their size even from arbitrary commuting matrices of any size: for all $\tau,\delta>0$ there are arbitrarily large totally unimodular
$C_1,\dots,C_r\in\GL K\Z$ with commutator ranks at most $\delta K$ and heights, taken over $\Q$, at most
$(\frac12\log2+\tau)K$ at distance at least $\min(1,2\tau/\log(3/2))K/\cH$,
$\cH=134\cdot10^{15}$, in some coordinate, from all commuting $r$-tuples of any size over fields of characteristic zero.

The proof of \cref{thm:rational} reads a subspace from products of the changed matrices. Let $A$
be diagonal and $B_0=I,B_1,\dots,B_4$ act on $V$, with $B_1,B_2,B_3$ commuting with $A$. On eleven
copies of $V$, indexed by the monomials of degree at most three in $x,y$ and a top slot, the shifts
$\Lx,\Ly$ multiply by $x,y$ and send $x^iy^{4-i}v$ to $B_iv$ in the top slot; they commute,
$\Lx^5=\Ly^5=0$, and $\Lx^i\Ly^{4-i}$ is $B_i$ from the constant to the top slot
(\cref{prop:encoding}). For a repair, after zero padding, first apply a polynomial $\varphi$ with $\varphi(0)=0$ and $\varphi(1+L)=L$ for $L^5=0$. The products $\varphi(X')^i\varphi(Y')^{4-i}$ commute with $T'$ and approximate the five maps $B_i$ from the constant slot to the top slot. A polynomial in $T'$ cuts the image of the product for $i=0$ to near the desired dimension and gives a
subspace that every $B_i$ expands little (\cref{sec:graded}). The
matrices $B_1,B_2,B_3$ come from $\SL3{\Fp p}$ acting on the projective plane and force such a
subspace near a sum of blocks, through the passage from projections to intersections of
\cref{sec:blocks}. The matrix $B_4$ has Cauchy entries $(i-j)^{-1}$ between the two halves of the
labels and crosses every such sum, while $(i-j)\cdot(i-j)^{-1}=1$ gives $\rk\comm A{B_4}=2m$
(\cref{sec:rational}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib. The
main results are results of batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0174}{\texttt{B0174}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author:
\begin{center}
\begin{tabular}{ll}
\Cref{thm:rational} & \texttt{R0439}\\
\Cref{cor:abelian-lie}(a) & \texttt{R0440}\\
\Cref{thm:presentation} & \texttt{R0441}\\
\Cref{thm:algebra} & \texttt{R0442}\\
\Cref{thm:integer} & \texttt{R0443}\\
\Cref{thm:height}(1) & \texttt{R0444}\\
\Cref{thm:monomial} & \texttt{R0445}
\end{tabular}
\end{center}
The batch contains \texttt{R0077} and \texttt{R0078} of batch \texttt{B0034} and \texttt{R0094} of
batch \texttt{B0041}. The other statements are declarations of batch \texttt{B0174} or of two Lake
projects of \cite{li2026math}:
\href{https://github.com/yifen9/math/tree/main/papers/P0060/lean}{\texttt{papers/P0060/lean}}, on
batch \texttt{B0174}, and
\href{https://github.com/yifen9/math/tree/main/papers/P0060/lean-pair}{\texttt{papers/P0060/lean-pair}},
on batch \href{https://github.com/clareLab/math/tree/\revB/batches/B0038}{\texttt{B0038}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}), whose result
\texttt{R0087} is the pair theorem. \Cref{cor:abelian-lie}(c) rests on both projects.
\Cref{app:lean} lists the declarations of every numbered statement.

\section{Rank and subspace defects}\label{sec:defs}

Sizes, arities and indices are natural numbers, and $\Fin n=\{0,\dots,n-1\}$. For a ring $R$,
$\Mat nR$ is the ring of matrices indexed by $\Fin n$ and $\GL nR$ its group of units;
$\comm AB=AB-BA$, $\rk$ is the unnormalised rank, $a\tm b=\max(a-b,0)$ on $\N$, and $\ceilN x$ is
the least natural number at least $x$. A ring map $f$ acts on matrices entrywise. $\dim V$ is the
dimension of $V$ if finite and $0$ otherwise. Fields range over an arbitrary
fixed universe; a field, set, group, algebra or inner product space called small is taken from the
lowest universe.

\begin{definition}[Notation]\label{def:pad}
Let $R$ have a zero, $n,M\in\N$ and $A\in\Mat nR$. Then $\pad_MA\in\Mat MR$ has entry $A_{ij}$ at
$(i,j)$ if $i<n$ and $j<n$, and $0$ otherwise. For a field $K$, $A\in\Mat nK$ and $B\in\Mat{n'}K$,
\[
\pd AB=\rk(\pad_MA-\pad_MB),\qquad M=\max(n,n').
\]
Let $V$ be a vector space over $K$, $B$ an endomorphism of $V$ and $U,W\le V$. Put
$\ex BW=\dim(W+BW)\tm\dim W$ and $\sd UW=(\dim U+\dim W)\tm2\dim(U\cap W)$. For $b\in\N$,
$\rep Bb$ is the endomorphism of $V^{\Fin b}$ acting by $B$ in every coordinate. For a finite
set $\iota$ and $L\in\C^{\iota\times\iota}$, $\hs L=\sum_{x,y}\abs{L_{xy}}^2$. On
$\C^{\Fin s\times\Fin m}$ and for $i\in\Fin s$, $I\subseteq\Fin s$, $\Pb i$ is the diagonal
projection onto the coordinates $(i,j)$ and $\VI I$ the subspace of vectors vanishing at all $(k,j)$
with $k\notin I$. For $A,A'\in\Mat nK$ the following hold.
\begin{enumerate}[label=(\roman*)]
\item If $n\le M$, then $\pad_M(AA')=\pad_MA\,\pad_MA'$, $\rk\pad_MA=\rk A$, and $\pad_MA=\pad_MA'$
implies $A=A'$. For all $n,M$, $\pad_M(A-A')=\pad_MA-\pad_MA'$, $\pad_nA=A$ and
$\pad_M(f(A))=f(\pad_MA)$ for a ring map $f$ from $K$ to a field.
\item If $n\le M$ and $B'\in\Mat MK$, then $\pd A{B'}=\rk(\pad_MA-B')$.
\item $\rk(A\pm A')\le\rk A+\rk A'$, and $\rk A=0$ implies $A=0$.
\item If $q\circ j=\mathrm{id}_{U'}$ for linear maps $j\colon U'\to E$, $q\colon E\to U'$ of $K$-spaces, then
$\psi(jGq)=j\,\psi(G)\,q$ for every endomorphism $G$ of $U'$ and every $\psi\in tK[t]$.
\end{enumerate}
For $n\le M$ padding is $A\mapsto\epsilon A\pi$ for the coordinate inclusion $\epsilon$ and restriction
$\pi$, where $\pi\epsilon=1$; this gives the product, rank and injectivity assertions of (i), and (ii).
The remaining identities of (i) hold entrywise, (iii) is subadditivity of rank, and (iv) follows
from $(jGq)^k=jG^kq$ for $k\ge1$.
\end{definition}

\begin{lemma}\label{lem:comparison}
Let $K$ be a field.
\begin{enumerate}[label=(\alph*)]
\item For endomorphisms $F,G,F',G',P,Q$ of a finite-dimensional space, $k\in\N$ and $q\in K[t]$:
$\rk(FG-F'G')\le\rk(F-F')+\rk(G-G')$, $\rk(F^k-F'^k)\le k\rk(F-F')$ and
$\rk(q(P)-q(Q))\le\deg_{\N}(q)\rk(P-Q)$, where $\deg_\N0=0$.
\item If $V$ is finite-dimensional, then $\ex BW$ is the rank of $W\to V\to V/W$, $w\mapsto Bw+W$;
$\dim U\le\dim W+\sd UW$, $\sd UW=\sd WU$ and $\ex BU\le\ex BW+\sd UW$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $FG-F'G'=(F-F')G+F'(G-G')$, subadditivity of rank gives the first bound, and induction on
$k$ the second. Let $d=\deg_\N q$ and
\[
Z=\bigcap_{j=0}^{d-1}(P^j)^{-1}\ker(P-Q).
\]
Each term has codimension at most $\rk(P-Q)$, so $Z$ has codimension at most $d\rk(P-Q)$ (for
$d=0$, $Z$ is the whole space). For $z\in Z$ and $j<d$, $P^jz\in\ker(P-Q)$, so $P^jz=Q^jz$ gives
$P^{j+1}z=QP^jz=Q^{j+1}z$; hence $P^j$ and $Q^j$ agree on $Z$ for $0\le j\le d$, and $q(P)-q(Q)$
vanishes on $Z$.

(b) The image of $W\to V/W$ is $(W+BW)/W$, which gives the first assertion, and the next two follow
from $\dim(U\cap W)\le\dim W$ and the definition. Let $Y=U\cap W$. As $Y+BY\le W+BW$,
$\ex BY\le\ex BW+\dim W-\dim Y$. Writing $U=Y+C$ with $\dim C=\dim U-\dim Y$, we have
$U+BU\le(Y+BY)+C+BC$, so $\ex BU\le\ex BY+\dim U-\dim Y$. Adding the two bounds gives
$\ex BU\le\ex BW+\sd UW$.
\end{proof}

\section{Reading a subspace from a repaired triple}\label{sec:graded}

This section turns a triple $T',X',Y'$ with $\comm{T'}{X'}=\comm{T'}{Y'}=0$ close in rank to an
encoded triple into a subspace of half dimension that five endomorphisms almost preserve. \Cref{sec:blocks}
gives hypothesis \eqref{eq:five-hyp} below, and \cref{sec:rational,sec:integer} combine both.

Let $V$ be a vector space over a field $K$ and $B_0,\dots,B_4\in\operatorname{End}(V)$. Let $\mathcal S$
be the set of eleven slots, the ten monomials $x^ay^c$ with $a+c\le3$ and a top slot $\top$, and
$\Gr V=V^{\mathcal S}$. For $h\in\Gr V$ and $a+c\le3$ put $(\Lx h)(x^ay^c)=h(x^{a-1}y^c)$ if $a\ge1$
and $0$ if $a=0$, $(\Ly h)(x^ay^c)=h(x^ay^{c-1})$ if $c\ge1$ and $0$ if $c=0$, and
\[
(\Lx h)(\top)=\sum_{a+c=3}B_{a+1}\,h(x^ay^c),\qquad(\Ly h)(\top)=\sum_{a+c=3}B_a\,h(x^ay^c).
\]
Thus $\Lx$ and $\Ly$ multiply the slots of degree at most two by $x$ and $y$, a product of degree four
$x^iy^{4-i}$ is read as $B_i$ in the top slot, and the top slot is sent to zero. Let
$\iota_\top\colon V\to\Gr V$ be the inclusion at $\top$, $\pi_1,\pi_{x^3}\colon\Gr V\to V$ the
projections to the slots $1$ and $x^3$, and $\diag A$ the action of $A\in\operatorname{End}(V)$ in
every slot. Under $\Ly^4$ a value $h(1)$ passes through $y,y^2,y^3$ and arrives at the top as
$B_0h(1)$. Under $\Ly\Lx^3$ it passes through $x,x^2,x^3$ and arrives as $B_3h(1)$; under $\Lx^3\Ly$
it passes through $y,xy,x^2y$ and arrives through $\Lx$, again as $B_3h(1)$.
Gel'fand and Ponomarev \cite[pp.~81--82]{GP69} treat the classification of pairs of commuting linear
transformations of a finite-dimensional space.

\begin{proposition}\label{prop:encoding}
Let $V$ be a vector space over a field $K$, $A,B_0,\dots,B_4\in\operatorname{End}(V)$, and let
$\Lx,\Ly$ on $\Gr V$ be formed from $B_0,\dots,B_4$.
\begin{enumerate}[label=(\alph*)]
\item $\Lx\Ly=\Ly\Lx$ and $\Lx^5=\Ly^5=0$.
\item If $B_0=1$, then $\Lx^i\Ly^{4-i}=\iota_\top B_i\pi_1$ for every $i\in\Fin5$.
\item If $A$ commutes with $B_0,B_1,B_2,B_3$, then $\diag A$ commutes with $\Ly$. If $A$ commutes
with $B_1,B_2,B_3$, then $\comm{\diag A}{\Lx}=\iota_\top\comm A{B_4}\pi_{x^3}$.
\end{enumerate}
\end{proposition}

\begin{proof}
All three are checked slot by slot. As traced above, a product of degree four reaches $\top$
with the coefficient $B_i$ of $x^iy^{4-i}$ in either order of the last two letters, which gives
$\Lx\Ly=\Ly\Lx$ and (b); each shift raises the degree and kills $\top$, so
fifth powers vanish. In (c), $\diag A$ commutes with every arrow except possibly those into $\top$,
which carry $B_0,\dots,B_3$ for $\Ly$ and $B_1,\dots,B_4$ for $\Lx$, with $B_4$ on the arrow from
$x^3$.
\end{proof}

By (b) and (c), commuting operators close to the products $\Lx^i\Ly^{4-i}$ and to $\diag A$ are
what a repair of an encoded triple provides. The next proposition extracts from them a subspace
that $B_1,\dots,B_4$ almost preserve. In its proof, Step 1 filters a subspace of $V^{\Fin b}$ by
layers and Step 2 cuts a perturbed image by a polynomial in $T'$.

\begin{proposition}\label{prop:five}
Let $K$ be an algebraically closed field, $V$ and $E$ finite-dimensional $K$-vector spaces,
$d_0=\dim V$, $b\in\N$ with $b\ge1$, and $\iota\colon V^{\Fin b}\to E$, $\pi\colon E\to V^{\Fin b}$
linear maps with $\iota$ injective and $\pi$ surjective. Let $A,B_0,\dots,B_4\in\operatorname{End}(V)$
with $B_0=1$, and $\gamma,c_1\in\R$ with $\gamma\ge0$, such that for every subspace $W\le V$
\begin{equation}\label{eq:five-hyp}
\tfrac12\min(\dim W,d_0-\dim W)\le\ex{B_4}W+\gamma\bigl(\ex{B_1}W+\ex{B_2}W+\ex{B_3}W\bigr)+c_1.
\end{equation}
Let $m_A\in\N$ with $\dim\ker(A-\mu)\le m_A$ for every $\mu\in K$. Let $T,T'\in\operatorname{End}(E)$
with $T\iota=\iota\rep Ab$, let $C'_0,\dots,C'_4\in\operatorname{End}(E)$ with $T'C'_i=C'_iT'$ for
every $i$, and let $r\in\N$ with $\rk(T'-T)\le r$ and $\rk(C'_i-\iota\rep{B_i}b\pi)\le4r$ for every
$i$. Then
\begin{equation}\label{eq:five-bound}
\frac{d_0}4-\frac{bm_A}2-bc_1\le r(54.5+144\gamma).
\end{equation}
\end{proposition}

\begin{proof}
By \cref{def:pad}, $\ex BZ+\dim Z=\dim(Z+BZ)$ for every subspace $Z$ of a finite-dimensional
space $U$ and $B\in\operatorname{End}(U)$.

Step 1 (layers). For $W\le V^{\Fin b}$ and $j\in\Fin b$ let $W_j\le V$ be the set of $j$-th
coordinates of the vectors of $W$ that vanish beyond $j$. Then for every $B\in\operatorname{End}(V)$,
$\sum_j\dim W_j=\dim W$ and $\sum_je_B(W_j)\le e_{\rep Bb}(W)$. By induction on $j$ it suffices
that if $p\colon U\to V$ and $F\in\operatorname{End}(U)$ satisfy $pF=Bp$ and $X\le U$, then
$e_F(\ker p\cap X)+e_B(pX)\le e_F(X)$; this is rank and nullity of $p$ on $X$ and on $X+FX$, as
$p(X+FX)=pX+BpX$ and $(\ker p\cap X)+F(\ker p\cap X)\le\ker p\cap(X+FX)$. It is applied to the
$j$-th coordinate projection, $F=\rep Bb$ and $X$ the vectors of $W$ vanishing beyond $j$, for which
$\ker p\cap X$ consists of those vanishing beyond $j-1$. Finally, for natural numbers $w_j\le d_0$,
rounding each $w_j$ to $0$ or $d_0$ gives $l\in\Z$ with
$\abs{\sum_jw_j-ld_0}\le M=\sum_j\min(w_j,d_0-w_j)$, and the cases $l\le0$ and $l\ge1$ give
$d_0-\abs{2\sum_jw_j-d_0}\le2M$.

Step 2 (a cut in a perturbed image). Let $U$ be a finite-dimensional $K$-space,
$\iota\colon U\to E$ injective and $\pi\colon E\to U$ surjective linear maps, $\alpha\in\operatorname{End}(U)$
and $\beta_0,\dots,\beta_4\in\operatorname{End}(U)$ with $\beta_0=1$, $T,T'\in\operatorname{End}(E)$ with
$T\iota=\iota\alpha$, and $C'_0,\dots,C'_4\in\operatorname{End}(E)$ with $T'C'_i=C'_iT'$. Let
$m_0,r,t\in\N$ with $t\le\dim U$, $\dim\ker(\alpha-\mu)\le m_0$ for every $\mu\in K$, $\rk(T'-T)\le r$
and $\rk(C'_i-\iota\beta_i\pi)\le4r$ for every $i$. Then there is $W\le U$ with
\[
t\le2\dim W+2m_0+26r,\qquad2\dim W\le t+8r,\qquad\ex{\beta_i}W\le48r\ \text{for every }i.
\]
Put $\hat C_i=\iota\beta_i\pi$. Then $\rk\hat C_0=\dim U$ and $\im\hat C_i\le\im\iota$. Let
$Z=\im C'_0$ and $Z_*=\sum_i\im C'_i\supseteq Z$. By \cref{def:pad}(iii),
$\abs{\dim Z-\dim U}\le4r$, and $\dim Z_*\le\dim\im\iota+\sum_i\rk(C'_i-\hat C_i)\le\dim U+20r$.
Since $T'C'_0=C'_0T'$, $Z$ is $T'$-invariant.

Each eigenspace of $T'$ on $Z$ has dimension at most $m_0+9r$. Indeed, for $\mu\in K$,
$(T-\mu)\hat C_0=\iota(\alpha-\mu)\pi$ has rank $\dim U-\dim\ker(\alpha-\mu)\ge\dim U-m_0$, and
\[
(T'-\mu)C'_0-(T-\mu)\hat C_0=(T'-T)C'_0+(T-\mu)(C'_0-\hat C_0)
\]
has rank at most $5r$. Hence $\dim(T'-\mu)Z=\rk((T'-\mu)C'_0)\ge\dim U-m_0-5r$, and by rank and
nullity $\dim(\ker(T'-\mu)\cap Z)\le\dim Z-\dim U+m_0+5r\le m_0+9r$.

Next, for an endomorphism $S$ of a finite-dimensional space $U'$, an $S$-invariant $Z\le U'$ with
$\dim(\ker(S-\mu)\cap Z)\le G$ for all $\mu\in K$, and $D\in\N$, there is $\psi\in K[z]$ with
$2\dim\psi(S)Z\le D$ and either $D\le2(\dim\psi(S)Z+G)$ or $\dim\psi(S)Z=\dim Z$. Start with
$\psi=1$. If $2\dim\psi(S)Z>D$, then $Y=\psi(S)Z$ is a nonzero $S$-invariant subspace of $Z$, so
$S$ has an eigenvalue $\mu$ on $Y$ because $K$ is algebraically closed, and
$1\le\dim(\ker(S-\mu)\cap Y)\le G$. Replacing $\psi$ by $(z-\mu)\psi$ lowers $\dim\psi(S)Z$ by at
least one and at most $G$, so the process stops, and when it stops after a step,
$D<2(\dim\psi(S)Z+G)$.

Apply this to $S=T'$, $Z$, $G=m_0+9r$, $D=t$, and put $Q=\psi(T')$, $Y=\im Q$ and $W=\pi Y$. As
$Q$ commutes with every $C'_i$, $C'_iY=Q\im C'_i$, while $\hat C_iY=\iota\beta_iW$, and
$\dim\hat C_0Y=\dim W$. Since $\dim F_1Y\le\dim F_2Y+\rk(F_1-F_2)$ for linear $F_1,F_2$,
$\abs{\dim QZ-\dim W}\le4r$. Hence $2\dim W\le2\dim QZ+8r\le t+8r$. If a cut occurred,
$t\le2\dim QZ+2m_0+18r\le2\dim W+2m_0+26r$; otherwise $\dim W\ge\dim Z-4r\ge\dim U-8r\ge t-8r$,
which gives the same bound. Let $S_W=\sum_i\beta_iW$. Then
$\iota S_W\le\sum_i\hat C_iY$ and $\sum_iC'_iY\le QZ_*$, and rank and nullity of $Q$ on
$Z\le Z_*$ give $\dim QZ_*+\dim Z\le\dim QZ+\dim Z_*$. Therefore
\[
\dim S_W\le\dim QZ_*+20r\le\dim QZ+(\dim Z_*-\dim Z)+20r\le\dim QZ+44r\le\dim W+48r.
\]
Since $\beta_0=1$, $W\le S_W$ and $\beta_iW\le S_W$, so $\ex{\beta_i}W+\dim W=\dim(W+\beta_iW)\le\dim S_W$
and $\ex{\beta_i}W\le48r$.

Conclusion. Take $U=V^{\Fin b}$, $\alpha=\rep Ab$, $\beta_i=\rep{B_i}b$, $t=d_0$ and
$m_0=bm_A$. Here $t\le bd_0=\dim U$ as $b\ge1$, and $\ker(\rep Ab-\mu)=\ker\rep{(A-\mu)}b$ has all
its layers in $\ker(A-\mu)$, so by Step 1 its dimension is at most $bm_A$. Step 2 gives $W$, and
then $\abs{2\dim W-d_0}\le2bm_A+26r$. Let $w_j=\dim W_j$. By Step 1, $\sum_jw_j=\dim W$ and
$\sum_j\ex{B_i}{W_j}\le\ex{\rep{B_i}b}W\le48r$ for each $i$. Applying \eqref{eq:five-hyp} to every
$W_j$ and summing, with $\gamma\ge0$,
\[
\frac{d_0-2bm_A-26r}4\le\frac{d_0-\abs{2\dim W-d_0}}4\le\frac12\sum_j\min(w_j,d_0-w_j)
\le48r+144\gamma r+bc_1,
\]
the second inequality by Step 1. This is \eqref{eq:five-bound}, as $26r/4+48r=54.5r$.
\end{proof}

\section{From projections to sums of blocks}\label{sec:blocks}


This section turns the Hilbert--Schmidt inequality \eqref{eq:rigidity-hyp}, verified in
\cref{sec:rational,sec:integer} for their block tests, into a statement about subspaces: a
subspace with small expansion under block diagonal unitaries is close to a sum of blocks $\VI I$.
\Cref{lem:crossing} then yields the hypothesis \eqref{eq:five-hyp} of \cref{prop:five}.

Throughout, $s,m\in\N$, $V=\C^{\Fin s\times\Fin m}$, a matrix $B$ indexed by $\Fin s\times\Fin m$
acts on $V$ by $v\mapsto Bv$, and $\Pb i$, $\VI I$ are as in \cref{def:pad}. Let $M$ be a complex
matrix with rows indexed by $\Fin s\times\Fin m$ and columns by $\Fin w$. For
$R\subseteq\Fin s\times\Fin m$ let $M_R$ consist of the rows of $M$ with index in $R$, and put
$R_I=(\Fin s\setminus I)\times\Fin m$. For an injection $e\colon\Fin w\to\Fin s\times\Fin m$ let
$M_e$ be the square matrix with rows $e(0),\dots,e(w-1)$ of $M$, $\kappa_e=\abs{\det M_e}^2$, and
$v(e)\in\R^{\Fin s}$ the count vector, $v(e)_i=\card{\{a:e(a)\in\{i\}\times\Fin m\}}$. If
$\det M_e\ne0$, $e$ is a row basis; $K(M)$ is the convex hull of the count vectors of row bases.

How far is $W=\im M$ from one $\VI I$? If $\rk M=w$, then $M$ maps $\ker M_{R_I}$ isomorphically
onto $W\cap\VI I$, and $\dim\VI I=m\card I$, so
\[
\dim(W\cap\VI I)=w-\rk M_{R_I},\qquad \sd W{\VI I}=w+m\card I-2\dim(W\cap\VI I).
\]
We now minimise over $I$.

\begin{proposition}\label{prop:minimax}
Let $s,m,w\in\N$ and let $M$ be a complex matrix with rows indexed by $\Fin s\times\Fin m$,
columns indexed by $\Fin w$ and $\rk M=w$, and let $W=\im M$. Then the set
$\{\sum_{i}\min(x_i,m-x_i):x\in K(M)\}$ has a greatest element, and this element equals
$\min_{I\subseteq\Fin s}\sd W{\VI I}$.
\end{proposition}

\begin{proof}
The rows of a row basis $e$ are independent, so at most $\rk M_{R_I}$ of them lie in $R_I$; by
the display above, $\sum_{i\in I}v(e)_i\ge\dim(W\cap\VI I)$, and $\sum_iv(e)_i=w$. Both properties
pass to $x\in K(M)$, hence for every $I$
\[
\sum_i\min(x_i,m-x_i)\le\sum_{i\in I}(m-x_i)+\sum_{i\notin I}x_i
=w+m\card I-2\sum_{i\in I}x_i\le\sd W{\VI I}.
\]

Let $I_0$ minimise $\sd W{\VI I}$ and put $f(p,x)=w+\sum_ip_i(m-2x_i)$. We show that for every
$p\in[0,1]^{\Fin s}$ some row basis $e$ has $\sd W{\VI{I_0}}\le f(p,v(e))$. For $s=0$ the assertion
is immediate. Otherwise take a bijection $\sigma$ with $p_{\sigma(0)}\le\dots\le p_{\sigma(s-1)}$,
let $L_n=\{\sigma(k):k\ge n\}$ for $0\le n\le s$, and let $\lambda_n\ge0$ be the consecutive
differences of $0\le p_{\sigma(0)}\le\dots\le p_{\sigma(s-1)}\le1$, so that $\sum_n\lambda_n=1$,
$p_i=\sum_{n:i\in L_n}\lambda_n$ and
\[
f(p,x)=\sum_{n=0}^s\lambda_n\Bigl(w+\sum_{i\in L_n}(m-2x_i)\Bigr).
\]
As $R_{L_0}\subseteq\dots\subseteq R_{L_s}$, a basis of the row space of $M$ chosen greedily, first
spanning the rows in $R_{L_0}$, then extended to span those in $R_{L_1}$, and so on, has exactly
$\rk M_{R_{L_n}}$ elements in $R_{L_n}$ for every $n$; listing it gives a row basis $e$. By the
display before the proposition the $n$-th bracket for $x=v(e)$ equals
$\sd W{\VI{L_n}}\ge\sd W{\VI{I_0}}$, and averaging proves the claim. In particular row bases exist.

The function $f$ is continuous and affine in each argument, and the cube and $K(M)$, the hull of
a finite nonempty set, are compact, convex and nonempty. Sion's minimax theorem, as proved in
Mathlib, gives $p_0\in[0,1]^{\Fin s}$ and $x_0\in K(M)$ such that $f(p_0,y)\le f(p,x_0)$ for all
$p$ in the cube and $y\in K(M)$. Take $e$ for $p_0$ and let $p_1$ be the indicator of
$\{i:m<2x_{0,i}\}$. As $\sum_ix_{0,i}=w$ and $\min(x,m-x)=x+\min(0,m-2x)$,
\[
\sd W{\VI{I_0}}\le f(p_0,v(e))\le f(p_1,x_0)=\sum_i\min(x_{0,i},m-x_{0,i}),
\]
which with the first display proves the proposition.
\end{proof}

R0336 of batch B0139 \cite[R0336, \texttt{Statements/Main.lean}, line~176]{clareB0139} states
that if $h\ge1$, $U_1,\dots,U_h$ are unitary $N\times N$ matrices with commutant $\mathcal C$, and
$\theta>0$ is such that every complex $N\times N$ matrix $T$ has some $Z\in\mathcal C$ with
$\theta\hs{T-Z}\le\frac1h\sum_j\hs{U_jT-TU_j}$, then every subspace $W\le\C^N$ has a subspace $Y$
invariant under all $U_j$ with $\sd WY\le(2/(\theta h))\sum_j\sd W{U_jW}$. In \cref{prop:rigidity} the hypothesis concerns
orthogonal projections only and allows an additive error $c_0$.

\begin{proposition}\label{prop:rigidity}
Let $s,m\in\N$, let $C\ge0$ and $c_0\ge0$ be real, and let $\mathcal B$ be a finite set of unitary
matrices $B$ indexed by $\Fin s\times\Fin m$ with $B_{(i,a),(j,b)}=0$ whenever $i\ne j$. Suppose
that every complex matrix $P$ indexed by $\Fin s\times\Fin m$ with $P^*=P$ and $P^2=P$ satisfies
\begin{equation}\label{eq:rigidity-hyp}
\hs{P-\sum_i\frac{x_i}m\Pb i}\le C\sum_{B\in\mathcal B}\hs{BP-PB}+c_0,\qquad
x_i=\sum_{a\in\Fin m}P_{(i,a),(i,a)},
\end{equation}
where $x_i/0=0$. Then for every subspace $W\le V$ there is $I\subseteq\Fin s$ with
\[
\sd W{\VI I}\le4C\sum_{B\in\mathcal B}\ex BW+2c_0.
\]
\end{proposition}

\begin{proof}
Step 1 (projections). Let $P^*=P=P^2$ and $Q^*=Q=Q^2$. Then $L=P-Q$ and $E=1-P-Q$ are self-adjoint with
$L^2+E^2=1$; if $S$ is the orthogonal projection onto $\im L$, then $L^2=SL^2S=S-(ES)^*ES$, so
$\hs L=\tr L^2\le\tr S=\rk L$. Moreover $\ker L$ contains the subspaces $\im P\cap\im Q$ and $\ker P\cap\ker Q$,
which meet in $0$; the latter contains $\ker(P+Q)$, as $v^*(P+Q)v=\nrm{Pv}^2+\nrm{Qv}^2$, and
$\im(P+Q)\subseteq\im P+\im Q$. Counting dimensions, $\rk L\le\sd{\im P}{\im Q}$. For unitary $B$ and $Q=BPB^*$
we have $\im Q=B\im P$, $\dim B\im P=\dim\im P$ and $BP-PB=(Q-P)B$, so, $B$ being unitary,
\begin{equation*}
\hs{BP-PB}=\hs{Q-P}\le\sd{B\im P}{\im P}=2\ex B{\im P}.
\end{equation*}

Step 2 (scaling). Let $\rk M=w$. For $N$ with $w$ columns and rank $w$, $\Pi(N)=N(N^*N)^{-1}N^*$ satisfies
$\Pi(N)^*=\Pi(N)=\Pi(N)^2$, $\im\Pi(N)=\im N$ and $\tr\Pi(N)=w$. Ordinary Cauchy--Binet gives a
sum over $w$-element row sets; each such set has $w!$ enumerations by injections, and the squared
absolute determinant is independent of the enumeration. Thus
$w!\det(N^*N)=\sum_e\abs{\det N_e}^2$ over all injections $e$. If $N'$ is $N$ with its $k$-th row $r$ replaced by
$0$, then $N'^*N'=N^*N-r^*r$, so $\det(N'^*N')=\det(N^*N)(1-\Pi(N)_{kk})$ by the matrix
determinant lemma, while $\det N'_e$ is $0$ if $k\in\im e$ and $\det N_e$ otherwise. The expansion
for $N'$ and $N$ gives
\[
w!\det(N^*N)\,\Pi(N)_{kk}=\sum_{e:\,k\in\im e}\abs{\det N_e}^2 .
\]
For $t\in\R^{\Fin s}$ let $D_t$ be diagonal with entry $\exp(t_i/2)$ at $(i,a)$. Then
$\abs{\det(D_tM)_e}^2=\kappa_e\exp(t\cdot v(e))$, and summing over $k\in\{i\}\times\Fin m$ shows
that the $i$-th block trace of $\Pi(D_tM)$ is
\[
g_i(t)=\sum_e\kappa_e\exp(t\cdot v(e))\,v(e)_i\Big/\sum_e\kappa_e\exp(t\cdot v(e)).
\]
Let $y=\sum_e\beta_ev(e)$ with $\beta_e\ge0$, $\sum_e\beta_e=1$ and $\kappa_e>0$ whenever
$\beta_e\ne0$, and let $\varepsilon>0$. Put $\kappa_*=\min\{\kappa_e:\beta_e\ne0\}$,
$Z_0=\sum_e\kappa_e$, $\eta=\varepsilon^2\kappa_*^2/(4Z_0+4)$, and
$\Psi(t)=\sum_e\kappa_e\exp(a_e(t))+\eta\sum_it_i^2$ with $a_e(t)=t\cdot(v(e)-y)$. On the closed
ball of radius $Z_0/\eta+1$ the function $\Psi$ attains its minimum at some $t$. As
$\Psi(t)\le\Psi(0)=Z_0$, we have $\eta\sum_jt_j^2\le Z_0$, so $\nrm t_2\le\sqrt{Z_0/\eta}<Z_0/\eta+1$,
$t$ is interior and
$\sum_e\kappa_e\exp(a_e)(v(e)_j-y_j)+2\eta t_j=0$ for every $j$. Since $\sum_e\beta_ea_e=0$, some
$e$ with $\beta_e\ne0$ has $a_e\ge0$, so $Z=\sum_e\kappa_e\exp(a_e)\ge\kappa_*$. Multiplying
numerator and denominator of $g_j(t)$ by $\exp(-t\cdot y)$ gives $g_j(t)-y_j=-2\eta t_j/Z$, and
$(2\eta t_j)^2\le4\eta Z_0\le\varepsilon^2\kappa_*^2\le\varepsilon^2Z^2$. Hence
\begin{equation*}
K(M)\subseteq\overline{\{g(t):t\in\R^{\Fin s}\}}.
\end{equation*}

Step 3 (conclusion). If $m=0$ then $V=0$ and $I=\emptyset$ works, the right side being nonnegative. Let $m>0$ and let the columns of $M$ be a
basis of $W$, so $w=\dim W$. As $D_tM$ has rank $w$, $P=\Pi(D_tM)$ is defined and $\im P=D_tW$, and since $D_t$ is
invertible and commutes with every $B\in\mathcal B$, $\ex B{D_tW}=\ex BW$; so
$\hs{BP-PB}\le2\ex BW$. Expanding diagonal entries, the left side of \eqref{eq:rigidity-hyp} is
$\hs P-\sum_i\abs{x_i}^2/m$, with $\hs P=\tr P=w$ and $x_i=g_i(t)$. By $C\ge0$ and continuity,
\[
w-\sum_ix_i^2/m\le2C\sum_{B\in\mathcal B}\ex BW+c_0\qquad(x\in K(M)),
\]
since every $x\in K(M)$ is a $y$ as above. By \cref{prop:minimax} some $x\in K(M)$ has
$\min_I\sd W{\VI I}\le\sum_i\min(x_i,m-x_i)$. Count vectors lie in $[0,m]^{\Fin s}$, so does $x$,
and $\sum_ix_i=w$; as $\min(x_i,m-x_i)\le2(x_i-x_i^2/m)$ on $[0,m]$, the sum is at most
$2(w-\sum_ix_i^2/m)\le4C\sum_B\ex BW+2c_0$.
\end{proof}

In both constructions the blocks form two halves; three tests are handled by
\cref{prop:rigidity}, and a fourth crosses the halves.

\begin{lemma}\label{lem:crossing}
Let $h,m\in\N$ and $s=2h$, let $B_0,\dots,B_4$ be endomorphisms of $V$ and let $C,c_0\in\R$. Suppose
that for every subspace $W\le V$ there is $I\subseteq\Fin s$ with
$\sd W{\VI I}\le4C(\ex{B_1}W+\ex{B_2}W+\ex{B_3}W)+2c_0$, and that every $I\subseteq\Fin s$, with $a$
and $b$ the numbers of its elements less than $h$ and at least $h$, satisfies
$m\min(a,h-b)\le\ex{B_4}{\VI I}$ and $m\min(b,h-a)\le\ex{B_4}{\VI I}$. Then every subspace
$W\le V$ satisfies
\[
\tfrac12\min(\dim W,sm-\dim W)\le\ex{B_4}W+6C\bigl(\ex{B_1}W+\ex{B_2}W+\ex{B_3}W\bigr)+3c_0 ,
\]
which is \eqref{eq:five-hyp} with $d_0=sm$, $\gamma=6C$ and $c_1=3c_0$.
\end{lemma}

\begin{proof}
Take $I$ for $W$ and put $D=\sd W{\VI I}$. As $a,b\le h$, the two minima add up to
$\min(\card I,s-\card I)$, so $m\min(\card I,s-\card I)\le2\ex{B_4}{\VI I}$. By
\cref{lem:comparison}(b), $\abs{\dim W-m\card I}\le D$ and $\ex{B_4}{\VI I}\le\ex{B_4}W+D$, so
$\min(\dim W,sm-\dim W)\le2\ex{B_4}W+3D$. Halve and bound $D$.
\end{proof}

\section{A rational triple with one defective commutator}\label{sec:rational}

This section proves \cref{thm:rational}. Fix an odd prime $p$, $m=p^2+p$ and $s=p-1=2h$, and
index $\C^{\Fin s\times\Fin m}$ by pairs $(i,k)$ with block $i$. The fifth test $B_4$ mixes the
halves $\{i<h\}$ and $\{i\ge h\}$ by Cauchy entries $(i-j)^{-1}$; against $A=\diag(i+1)\otimes I_m$
the factor $i-j$ cancels them, so $\comm A{B_4}$ is a pair of opposite all-ones rectangles tensored
with $I_m$, of rank $2m$. The other three tests commute with $A$ and must force every subspace of
small expansion close to some $\VI I$, which the rectangles then cut (\cref{lem:crossing}); they
come from $\SL3{\Fp p}$ acting on the projective plane. Lubotzky and Zelmanov obtain dimension
expanders from irreducible unitary representations through a Kazhdan constant
\cite[Proposition~2.1, p.~3]{LZ08} and generate $SL_3(\Z)$ by the cyclic permutation of the
basis and an elementary matrix \cite[\S3.I, p.~5]{LZ08}; below we use the same cyclic generator and
the transposed elementary generator. Glebsky and Rivera use a Cauchy matrix for a single matrix
with simple spectrum that stays fixed \cite[Theorem~8 and Proposition~9, p.~10, and the proof of
Theorem~8, p.~11]{GR08}.

\begin{lemma}\label{lem:specialisation}
Let $F$ be a field of characteristic zero, $\iota$ a finite set, $M\in\N$, $Z_i\in\Mat M\Q$ and
$Z'_i\in\Mat MF$ for $i\in\iota$, and $E\subseteq\iota\times\iota$ with $Z'_aZ'_b=Z'_bZ'_a$ for all
$(a,b)\in E$. Then there are $Z''_i\in\Mat M\C$ with $Z''_aZ''_b=Z''_bZ''_a$ for all $(a,b)\in E$
and $\rk(Z_i-Z''_i)\le\rk(Z_i-Z'_i)$ for every $i$, where $Z_i$ is mapped into $\C$ and into $F$
respectively.
\end{lemma}

\begin{proof}
Write $Z_i-Z'_i=P_iQ_i$ with $P_i\in F^{M\times r_i}$, $Q_i\in F^{r_i\times M}$ and $r_i$ the rank,
the columns of $P_i$ being a basis of the column space. Let $R\subseteq F$ be the $\Q$-subalgebra
generated by all entries of $Z'_i,P_i,Q_i$, and choose a maximal ideal $\mathfrak m$ of $R$. By
Zariski's lemma, the field $R/\mathfrak m$, being a finitely generated $\Q$-algebra, is a finite
extension of $\Q$; choose an embedding $R/\mathfrak m\hookrightarrow\C$ and let $\sigma\colon R\to\C$
be the composite. The commutations and factorisations hold in $R$, so $Z''_i=\sigma(Z'_i)$ satisfy
the commutations and $Z_i-Z''_i=\sigma(P_i)\sigma(Q_i)$ has rank at most $r_i$.
\end{proof}

\begin{proposition}\label{prop:two-generators}
Let $p$ be a prime, $\mathcal K$ a small complex inner product space and $\rho$ a homomorphism from
$\SL3{\Fp p}$ to the monoid of linear isometries of $\mathcal K$. Let $a=I+E_{01}$ and let $b$ have
entries $b_{ij}=1$ if $i\equiv j+1\pmod 3$ and $0$ otherwise. If $v\in\mathcal K$ is orthogonal to
every $u$ with $\rho(g)u=u$ for all $g$, then
\[
\nrm v\le38404\max\bigl(\nrm{\rho(a)v-v},\nrm{\rho(b)v-v}\bigr).
\]
\end{proposition}

\begin{proof}
Write $E_{kl}(t)=I+tE_{kl}$ for $k\ne l$; the displacement $\nrm{\rho(g)v-v}$ is subadditive in $g$
and invariant under $g\mapsto g^{-1}$. Let $\beta$ be the maximum in the assertion.

Step 1 (unit elementary matrices). Conjugating $a$ by $b^{\pm1}$ gives $E_{12}(1)$ and $E_{20}(1)$
at cost $3\beta$. For distinct $i,j,k$ the identity $E_{ij}(1)E_{jk}(1)=E_{ik}(1)E_{jk}(1)E_{ij}(1)$
writes $E_{ik}(1)$ as the group commutator $E_{ij}(1)E_{jk}(1)E_{ij}(1)^{-1}E_{jk}(1)^{-1}$ (not
the additive commutator $\comm\cdot\cdot$), which gives $E_{02}(1),E_{21}(1),E_{10}(1)$ at cost
$8\beta,8\beta,12\beta$. So every $E_{kl}(1)$ moves $v$ by at most $\epsilon=12\beta$.

Step 2 (all elementary matrices). The spectral-measure argument on the dual of the translation
group is that of Burger \cite[\S1, Proposition~1, p.~39]{Burger91} for $SL_2(\Z)\ltimes\Z^2$ and of
Kassabov \cite[Lemmas~4.3--4.6, pp.~7--8]{Kassabov} for $SL_p(\Z)\ltimes\Z^p$. We show that every
$E_{kl}(t)$ moves $v$ by at most $\gamma=2\sqrt{16\epsilon\nrm v+5\epsilon^2}$. Fix a column $c$ and
the other indices $i,j$, let $\sigma(x)=\rho(E_{ic}(x_1)E_{jc}(x_2))$, a representation of
$\Fp p^2$, and $P_\theta=p^{-2}\sum_x\chi_\theta(-x)\sigma(x)$ for the characters
$\chi_\theta(x)=\exp(2\pi\sqrt{-1}(x_1\theta_1+x_2\theta_2)/p)$. These are orthogonal projections
with orthogonal ranges and sum $1$, and $\sigma(y)P_\theta=\chi_\theta(y)P_\theta$; so with
$\mu(\theta)=\nrm{P_\theta v}^2$,
\[
\nrm{\sigma(y)v-v}^2=\sum_\theta\abs{\chi_\theta(y)-1}^2\mu(\theta).
\]
Call $\theta$ central if its least absolute residues satisfy $4\abs{\theta_1},4\abs{\theta_2}<p$;
otherwise one unit translation has $\abs{\chi_\theta-1}^2\ge2$, so the non-central mass is at most
$c_0=\epsilon^2$. Write $S_t=\rho(E_{ij}(t))$. Conjugation by $E_{ij}(t)$ sends
$E_{ic}(x_1)E_{jc}(x_2)$ to $E_{ic}(x_1+tx_2)E_{jc}(x_2)$, so $S_tP_\theta S_t^{-1}=P_{\theta'}$ with
$\theta'=(\theta_1,\theta_2-t\theta_1)$; likewise $E_{ji}(t)$ gives $\theta'=(\theta_1-t\theta_2,\theta_2)$.
Hence the mass of the image of a set of characters under such a shear is the squared norm of the
projection of the original set applied to $S_t^{-1}v$, and it differs from the original mass by at
most $2\nrm v\nrm{S_tv-v}$, which for $t=\pm2$ is at most $\eta=4\epsilon\nrm v$. Split the central
$\theta\ne0$ into the sectors $I=\{\abs{\theta_2}<\abs{\theta_1}\}$, $J=\{\abs{\theta_1}<\abs{\theta_2}\}$
and the diagonals $P=\{\theta_2=\theta_1\}$, $M=\{\theta_2=-\theta_1\}$. The central parts of the
images of $I\cup P$ under $\theta_2\mapsto\theta_2+2\theta_1$ and of $I\cup M$ under
$\theta_2\mapsto\theta_2-2\theta_1$ lie in $J$ and are separated by the sign of $\theta_1\theta_2$:
if such an image is central, the unreduced coordinate $\theta_2\pm2\theta_1$ has absolute value
$<3p/4$ and its least residue has absolute value $<p/4$; their difference is a multiple of $p$ of
absolute value $<p$, so they coincide. The same holds for $J$ under $\theta_1\mapsto\theta_1\pm2\theta_2$.
With masses denoted by the same letters,
\[
2I+P+M\le J+2\eta+2c_0,\qquad2J\le I+2\eta+2c_0,
\]
so $\nrm{v-P_0v}^2\le4\eta+5c_0=16\epsilon\nrm v+5\epsilon^2$. As $\sigma(x)$ fixes $P_0v$,
$\nrm{\sigma(x)v-v}\le2\nrm{v-P_0v}\le\gamma$, and every $E_{kl}(t)$ is $\sigma(t,0)$ or $\sigma(0,t)$
for $c=l$.

Step 3 (all of $\SL3{\Fp p}$). Every $g$ is a product of at most ten elementary matrices. If the
first column has a nonzero entry below its first entry, one row addition makes the pivot $1$;
otherwise first add the first row to another row. Two row additions clear the rest of the column
and two column additions clear the rest of the row. The remaining determinant-one $2\times2$ block
takes at most four additions by the same pivot argument. So $g$ moves $v$ by at most $10\gamma$. As
$\sum_g\rho(g)v$ is invariant, $\sum_g\langle\rho(g)v,v\rangle=0$, so some $g$ has
$2\nrm v^2\le\nrm{\rho(g)v-v}^2\le400(16\epsilon\nrm v+5\epsilon^2)$, that is,
$\nrm v^2\le3200\epsilon\nrm v+1000\epsilon^2$. Hence
$\nrm v\le(1600+\sqrt{1600^2+1000})\epsilon\le\frac{38404}{12}\epsilon=38404\beta$.
\end{proof}

For $g\in\SL3{\Fp p}$, acting on $\Pl p$ through lines of $\Fp p^3$, let
$\Pi(g)\in\C^{\Pl p\times\Pl p}$ have entry $1$ at $(x,y)$ if $x=gy$ and $0$ otherwise; $J$ is the
all-ones matrix on $\Pl p$. The same construction for $SL_2(\Fp p)$ acting on the projective line is
\cite[\S3.III, p.~6]{LZ08}.

\begin{lemma}\label{lem:plane}
Let $p$ be a prime and $m=p^2+p$.
\begin{enumerate}[label=(\alph*)]
\item $\card{\Pl p}=p^2+p+1$.
\item There is $\Phi\in\C^{\Pl p\times\Fin m}$ with $\Phi^*\Phi=I$,
$\Phi\Phi^*=I-(p^2+p+1)^{-1}J$ and $J\Phi=0$. Fix one and put $U(g)=\Phi^*\Pi(g)\Phi\in\Mat m\C$.
Then $U(gg')=U(g)U(g')$, $U(1)=I$, $U(g)^*=U(g^{-1})$ and $\tr U(g)$ is the number of points fixed
by $g$ minus one.
\item If $K\in\Mat m\C$ commutes with every $U(g)$, then $K=(\tr K/m)I$.
\item If $g^{-1}g'=I+tE_{01}$ with $t\ne0$, then $m\le\hs{U(g)-U(g')}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) counts nonzero vectors modulo scalars. For (b) take an orthonormal basis of the sum-zero
vectors; $\Pi(g)$ commutes with $J$, so $\Pi(g)\Phi\Phi^*=\Phi\Phi^*\Pi(g)$, which gives
multiplicativity, and $\tr U(g)=\tr\Pi(g)-\tr(J\Pi(g))/(p^2+p+1)$. For (c), $\Phi K\Phi^*$ commutes
with every $\Pi(g)$; two distinct points have independent representatives, completed to a basis of
determinant one, so $\SL3{\Fp p}$ is transitive on ordered pairs of distinct points and
$\Phi K\Phi^*=\alpha I+\beta J$, whence $K=\alpha I$. For (d),
$\hs{U(g)-U(g')}=2m-2\operatorname{Re}\tr U(g^{-1}g')$, and $I+tE_{01}$ moves all $p^2$ points
$[x:1:y]$, so $\tr U(g^{-1}g')\le p$ and the norm is at least $2p^2\ge m$.
\end{proof}

Let $o=[1:0:0]$, fix a bijection $k\mapsto z_k$ from $\Fin m$ to $\Pl p\setminus\{o\}$, and for a
field $K$ let $R_K(g)\in\Mat mK$ have entry $[z_k=gz_l]-[z_k=go]$ at $(k,l)$, with $[\cdot]\in\{0,1\}$;
this is the action on the basis $e_z-e_o$ of the sum-zero vectors.

\begin{lemma}\label{lem:mixing}
Let $p$ be a prime, $m=p^2+p$, $h\ge1$, $s=2h$ and $K$ a field. Define
$B_0,\dots,B_4,A\in K^{(\Fin s\times\Fin m)^2}$ by $B_0=I$, $B_1=I_s\otimes R_K(a)$,
$B_2=I_s\otimes R_K(b)$ with $a,b$ as in \cref{prop:two-generators}, $B_3$ block diagonal with
$i$-th block $R_K(I+(i+1)E_{01})$, $B_4=c\otimes I_m$ where $c_{ij}=(i-j)^{-1}$ (with $0^{-1}=0$) if exactly one of
$i,j$ is less than $h$ and $c_{ij}=0$ otherwise, and $A=\diag(i+1)\otimes I_m$. Let $\Xi$ have entry
$1$ at $((i,k),(j,l))$ if $k=l$ and exactly one of $i,j$ is less than $h$, and $0$ otherwise.
\begin{enumerate}[label=(\alph*)]
\item $AB_i=B_iA$ for $i\le3$ and $\rk\Xi=2m$. If $K$ has characteristic zero, then
$AB_4-B_4A=\Xi$, and each $B_i$ is the image of the corresponding matrix over $\Q$.
\item If $K=\C$ and $s<p$, then for every subspace $W\le\C^{\Fin s\times\Fin m}$
\[
\tfrac12\min(\dim W,sm-\dim W)\le\ex{B_4}W+6\cdot9\cdot39600^2\bigl(\ex{B_1}W+\ex{B_2}W+\ex{B_3}W\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $B_0,\dots,B_3$ are block diagonal and $A$ is scalar on each block, so $AB_i=B_iA$ for
$i\le3$. Over any field, $\Xi$ records the two half sums and exchanges them: it factors through
$K^{\{0,1\}\times\Fin m}$, recording for each $k$ the sums over the two halves, so $\rk\Xi\le2m$, and
it sends a vector supported on the blocks $0$ and $h$ to a vector whose blocks $h$ and $0$ are these
two blocks, so $\rk\Xi\ge2m$. Now assume characteristic zero. The entry of $AB_4-B_4A$ at
$((i,k),(j,l))$ is $(i-j)c_{ij}[k=l]$; distinct indices have distinct images in $K$, so
$(i-j)c_{ij}=1$ across the two halves and $AB_4-B_4A=\Xi$. The entries of the $B_i$ are $0$, $\pm1$
or $(i-j)^{-1}$, so each $B_i$ is the image of the corresponding matrix over $\Q$.

(b) First replace $B_1,B_2,B_3$ by $U_1=I_s\otimes U(a)$, $U_2=I_s\otimes U(b)$ and $U_3$ with
blocks $U(g_i)$, $g_i=I+(i+1)E_{01}$; these are distinct block diagonal unitaries ($a$ fixes $o$ and
$b$ does not, and $U(I+2E_{01})\ne U(a)$). We verify \eqref{eq:rigidity-hyp} for them. For a matrix
$P$ write
\[
P-\sum_i\frac{\tr P_{ii}}m\Pb i=Z+e\otimes I_m,
\]
where $Z$ has blocks $Z_{ij}=P_{ij}-(\tr P_{ij}/m)I$ of trace zero and $e_{ij}=\tr P_{ij}/m$ for
$i\ne j$, $e_{ii}=0$; the two terms are orthogonal. The matrices invariant under conjugation by every
$I_s\otimes U(g)$ have scalar blocks by \cref{lem:plane}(c), so $Z$ is orthogonal to them, and as
$U_1$, $U_2$ commute with $e\otimes I_m$ and with the block scalars, \cref{prop:two-generators} for
this conjugation representation gives, as $38404\le39600$,
\[
\hs Z\le39600^2\bigl(\hs{\comm{U_1}P}+\hs{\comm{U_2}P}\bigr).
\]
The block commutator of $U_3$ with the off-diagonal part is
\[
\comm{U_3}{e\otimes I_m}_{ij}=e_{ij}\bigl(U(g_i)-U(g_j)\bigr),
\]
and $g_i^{-1}g_j=I+(j-i)E_{01}$ with $j-i\ne0$ in $\Fp p$ for $i\ne j$, as $s<p$; so
\cref{lem:plane}(d) gives $\hs{e\otimes I_m}=m\sum_{i,j}\abs{e_{ij}}^2\le\hs{\comm{U_3}{e\otimes I_m}}$.
As $U_3$ commutes with the block scalars, $\comm{U_3}{e\otimes I_m}=\comm{U_3}P-\comm{U_3}Z$, and
$\hs{\comm{U_3}Z}\le4\hs Z$ since $U_3$ is unitary, so
\[
\hs{e\otimes I_m}\le2\hs{\comm{U_3}P}+8\hs Z .
\]
Adding $\hs Z$, \eqref{eq:rigidity-hyp} holds with $C=9\cdot39600^2$ and $c_0=0$. This gives the
first hypothesis of \cref{lem:crossing}: by \cref{prop:rigidity}, every $W$ has some $I$ with
$\sd W{\VI I}\le4C(\ex{U_1}W+\ex{U_2}W+\ex{U_3}W)$.

The second hypothesis comes from the Cauchy entries of $B_4$. Let $I\subseteq\Fin s$ meet the lower
half in $a'$ and the upper half in $b'$ indices. Let $\mathcal R$ be the upper indices outside $I$
and $Q\subseteq I$ a set of $\min(a',h-b')$ lower indices. If $Q=\varnothing$ the asserted bound is
zero, so assume $Q\ne\varnothing$. If $v\in\VI Q$ and $B_4v$ vanishes on the blocks in $\mathcal R$, then for each $k$ the
function $\sum_{q\in Q}v_{q,k}/(z-q)$ vanishes at the $h-b'\ge\card Q$ points of $\mathcal R$;
multiplying by $\prod_{q\in Q}(z-q)$ leaves a polynomial of degree less than $\card Q$ with these
zeros, hence zero, and evaluating it at $q$ gives $v_{q,k}=0$. Since restriction to $\mathcal R$
vanishes on $\VI I$, the map $\VI I\to V/\VI I$ induced by $B_4$ has rank at least $\dim\VI Q$, so
$m\min(a',h-b')\le\ex{B_4}{\VI I}$ by \cref{lem:comparison}(b), and symmetrically
$m\min(b',h-a')\le\ex{B_4}{\VI I}$. \Cref{lem:crossing} now gives the assertion for
$B_0,U_1,U_2,U_3,B_4$.

Finally let $E\in\C^{\Pl p\times\Fin m}$ have columns $e_{z_k}-e_o$. Then $\Pi(g)E=ER_\C(g)$,
$JE=0$ and hence $U(g)\Phi^*E=\Phi^*ER_\C(g)$; as $\Phi\Phi^*E=E$ and the rows $z_k$ of $E$ form the
identity, $\Phi^*E$ is invertible. So $S=I_s\otimes\Phi^*E$ is invertible, $SB_i=U_iS$ for
$i=1,2,3$, and $S$ commutes with $B_0$ and $B_4$. As $\dim SW=\dim W$ and $\ex{B_i}W=\ex{U_i}{SW}$,
the assertion holds for $B_0,\dots,B_4$.
\end{proof}

\begin{proof}[Proof of \cref{thm:rational}]
Let $p$ be an odd prime, $s=p-1=2h$, $m=p^2+p$ and $N=11sm$. Take $B_0,\dots,B_4,A$ of
\cref{lem:mixing} over $\Q$, form the eleven-slot space $\Gr V$ of \cref{prop:encoding} for
$V=\Q^{\Fin s\times\Fin m}$ with its shifts $\Lx,\Ly$, and identify $\Gr V$ with $\Q^N$ by a
bijection of $\Fin N$ with the eleven slots times $\Fin s\times\Fin m$. Let $T,X,Y$ be the matrices of
the diagonal action of $A$, of $1+\Lx$ and of $1+\Ly$. Then $T$ is diagonal with entry $i+1$ on the
$11m$ coordinates of block $i$; $(X-I)^5=\Lx^5=0$ and $(Y-I)^5=0$, so $X,Y$ are units, and $T$ is one as its diagonal entries are nonzero; $\comm XY=0$
since the shifts commute; $\comm TY=0$ and $\comm TX$ is the top inclusion composed with
$\comm A{B_4}$ and the projection from the slot $x^3$, by \cref{prop:encoding} and
\cref{lem:mixing}(a), so $\rk\comm TX=2m$.

We use \cref{prop:encoding} through two consequences of \cref{prop:five}, stated in the generality
in which \cref{sec:integer,sec:algebra} use them again. Let $K$ be algebraically closed, $V$
finite-dimensional, and let $A$, $B_0=1,B_1,\dots,B_4$, $d_0=\dim V$, $b\ge1$, $\gamma\ge0$, $c_1$
and $m_A$ be as in \cref{prop:five}, with \eqref{eq:five-hyp} for every $W\le V$. Let $E$ be a
finite-dimensional $K$-space, $j\colon\Gr V^{\Fin b}\to E$ and $q\colon E\to\Gr V^{\Fin b}$ linear
with $qj=1$, and $T\in\operatorname{End}(E)$ with $Tj=j\rep{(\diag A)}b$. If
$T',L',L''\in\operatorname{End}(E)$ satisfy $T'L'=L'T'$, $T'L''=L''T'$, and $r\in\N$ satisfies
$\rk(T'-T)\le r$, $\rk(L'-j\rep{\Lx}bq)\le r$ and $\rk(L''-j\rep{\Ly}bq)\le r$, then
\begin{equation}\label{eq:encoding-direct}
\frac{d_0}4-\frac{bm_A}2-bc_1\le r(54.5+144\gamma).
\end{equation}
Indeed, $j$ is injective and $q$ surjective; let $\iota=j\iota_\top^b$ and $\pi=\pi_1^bq$, where
$\iota_\top^b,\pi_1^b$ apply $\iota_\top,\pi_1$ in every coordinate, so that $\iota$ is injective,
$\pi$ surjective and $T\iota=\iota\rep Ab$ as $\diag A\,\iota_\top=\iota_\top A$. The products
$C'_i=L'^iL''^{4-i}$, $i\in\Fin5$, commute with $T'$, and since $qj=1$ and $i+(4-i)\ge1$,
\[
(j\rep{\Lx}bq)^i(j\rep{\Ly}bq)^{4-i}=j\,\rep{(\Lx^i\Ly^{4-i})}b\,q
=j\,\rep{(\iota_\top B_i\pi_1)}b\,q=\iota\rep{B_i}b\pi
\]
by \cref{prop:encoding}(b). By \cref{lem:comparison}(a), $\rk(C'_i-\iota\rep{B_i}b\pi)\le4r$, and
\cref{prop:five} applies. If moreover $X,Y\in\operatorname{End}(E)$, $\ell\in\N$ with $\ell\ge1$ and
$\varphi\in K[z]$ with $\deg_\N\varphi\le\ell$, $\varphi(X)=j\rep{\Lx}bq$ and
$\varphi(Y)=j\rep{\Ly}bq$, and $T',X',Y'\in\operatorname{End}(E)$ satisfy $T'X'=X'T'$, $T'Y'=Y'T'$,
$\rk(T'-T)\le r$, $\rk(X'-X)\le r$ and $\rk(Y'-Y)\le r$, then
\begin{equation}\label{eq:encoding-poly}
\frac{d_0}4-\frac{bm_A}2-bc_1\le\ell r(54.5+144\gamma),
\end{equation}
by \eqref{eq:encoding-direct} for $L'=\varphi(X')$, $L''=\varphi(Y')$ and $\ell r$ in place of $r$:
these commute with $T'$, $\rk(\varphi(X')-\varphi(X))\le\ell r$ by \cref{lem:comparison}(a), likewise for
$Y$, and $\rk(T'-T)\le r\le\ell r$.

Let $F$ have characteristic zero, $T',X',Y'\in\Mat{N'}F$ with $\comm{T'}{X'}=\comm{T'}{Y'}=0$,
$M=\max(N,N')$, and let $r$ be the largest of the three distances, which are
$\rk(\pad_MT-\pad_MT')$ and so on with $T,X,Y$ mapped into $F$; suppose $r<N/\cD$. If $r=0$, then
$\pad_M(TX)=\pad_M(T')\pad_M(X')=\pad_M(XT)$ by \cref{def:pad}(i),(iii), so $TX=XT$, a
contradiction. If $r\ge1$ and $p=3$, then $N/\cD=264/(644\cdot10^{13})<1\le r$. Let $p\ge5$, so
$h\ge2$. Padding preserves products, so \cref{lem:specialisation} applied to
$\pad_MT,\pad_MX,\pad_MY$ and $\pad_MT',\pad_MX',\pad_MY'$ with the pairs $(0,1),(0,2)$ gives a
complex triple satisfying the two commutations at padded rank errors at most $r$, the complex
versions of $T,X,Y$ being their images by \cref{lem:mixing}(a). Apply \eqref{eq:encoding-poly}
with $K=\C$, $b=1$, $V_\C=\C^{\Fin s\times\Fin m}$, $j$ the inclusion $\Gr{V_\C}\to\C^N\to\C^M$, $q$ the coordinate restriction
followed by the inverse identification, and $\varphi(z)=(z-1)(1+(z-1)^5)$ of degree six:
$\varphi(0)=0$ and $\varphi(1+L)=L$ if $L^5=0$, so $\varphi(\pad_MX)=j\Lx q$ and $\varphi(\pad_MY)=j\Ly q$ by
\cref{def:pad}(iv). Hypothesis \eqref{eq:five-hyp} holds with $\gamma=6\cdot9\cdot39600^2$ and
$c_1=0$ by \cref{lem:mixing}(b), as $s<p$, and every eigenspace of $A$ lies in one block, so
$m_A=m$. Thus \eqref{eq:encoding-poly} reads $sm/4-m/2\le6\Gam r$, where $\Gam$ is the coefficient
$54.5+144\gamma$ of \eqref{eq:five-bound} for this $\gamma$:
\[
\Gam=54.5+144(6\cdot9\cdot39600^2)=12\,194\,012\,160\,054.5 .
\]
As $s\ge4$, $sm/8\le6\Gam r$, that is $N\le528\Gam r\le\cD r$ since
$528\Gam=6\,438\,438\,420\,508\,776\le\cD$; this contradicts $r<N/\cD$.
\end{proof}

For small primes the separation says no more than $\comm TX\ne0$. Over every field $F$, if
$T,X\in\Mat nF$ and $TX\ne XT$, then $\max\{\pd T{T'},\pd X{X'}\}\ge1$ for every $n'\in\N$ and all
$T',X'\in\Mat{n'}F$ with $T'X'=X'T'$: otherwise both padded differences vanish, and the padded
commutator $\comm TX$ equals the padded $\comm{T'}{X'}=0$. If $p\le83656$, then $N\le\cD$. Hence for
every odd prime $p\le83656$ there are units $T,X,Y\in\Mat N\Q$ with $XY=YX$, $TY=YT$,
$\rk\comm TX=2m$ and $TX\ne XT$ such that for every field $F$ of characteristic zero the inequality
$\max\{\pd T{T'},\pd X{X'},\pd Y{Y'}\}\ge N/\cD$ for all $n'$ and all $T',X',Y'\in\Mat{n'}F$ with
$T'X'=X'T'$ and $T'Y'=Y'T'$ holds if and only if $TX\ne XT$.

\section{Sparse totally unimodular triples}\label{sec:integer}

The construction of \cref{thm:rational} becomes integral when the diagonal labels are replaced
by a cyclic shift of $s$ copies of the full projective plane and the half interval by a partial map;
an appended identity summand fixes the size.

\begin{theorem}\label{thm:integer}
Let $\delta>0$ be real and $s=2(\ceilN{1/\delta}+4)$. For every $K\in\N$ with
$K\ge44s(129600s)$ there are $T,X,Y\in\Mat K\Z$ such that $T$ is the permutation matrix of a
permutation of $\Fin K$, all entries of $X$ and $Y$ lie in $\{0,1\}$, $(X-I)^5=(Y-I)^5=0$, each
of $T,X,Y,T^{-1},X^{-1},Y^{-1}$ is totally unimodular and has at most eleven nonzero entries in
each row and in each column, $XY=YX$, $TY=YT$ and $\rk\comm TX\le\delta K$ (rank over $\Z$), and
such that for every field $F$ of characteristic zero, every $n'\in\N$ and all
$T',X',Y'\in\Mat{n'}F$ with $\comm{T'}{X'}=\comm{T'}{Y'}=0$, with $T,X,Y$ mapped into $\Mat KF$
by $\Z\to F$,
\[
\max\{\pd T{T'},\pd X{X'},\pd Y{Y'}\}\ge K/\cJ,\qquad \cJ=31\cdot10^{16}.
\]
\end{theorem}

For every such $\delta$ and $K$ the triple can be chosen with all properties of \cref{thm:integer}
and, in addition, with at most five nonzero entries in each row and at most two in each column of
$X$ and of $Y$, and at most eleven in each row and at most five in each column of $X^{-1}$ and of
$Y^{-1}$.

If moreover $K\le\cJ$, the separation says no more than $\comm TX\ne0$: by the bound
$\max\{\pd T{T'},\pd X{X'}\}\ge1$ after the proof of \cref{thm:rational}, there are $T,X,Y\in\Mat K\Z$ with $T$ a
permutation matrix, $(X-I)^5=(Y-I)^5=0$, $XY=YX$, $TY=YT$, $\rk\comm TX\le\delta K$ and $TX\ne XT$
such that for every field $F$ of characteristic zero the inequality of \cref{thm:integer} for all
$n'$ and all $T',X',Y'\in\Mat{n'}F$ with $\comm{T'}{X'}=\comm{T'}{Y'}=0$ holds if and only if
$TX\ne XT$.

Let $p$ be a prime, $\bar m=\card{\Pl p}=p^2+p+1$, and let $\SL3{\Fp p}$
act on $\Fin{\bar m}$, $g\cdot j=\nu^{-1}(g\,\nu(j))$, through a fixed bijection
$\nu\colon\Fin{\bar m}\to\Pl p$. Let $s\ge1$ and $h,e\in\N$, identify $\Fin s$ with $\Z/s$, and let
$V=\Fin s\times\Fin{\bar m}$. With $a,b$ the generators of \cref{prop:two-generators}, define
partial maps $\beta_0,\dots,\beta_4$ of $V$ by
\[
\beta_0(t,j)=(t,j),\quad\beta_1(t,j)=(t,a\cdot j),\quad\beta_2(t,j)=(t,b\cdot j),\quad
\beta_3(t,j)=(t+j,j),
\]
and $\beta_4(t,j)=(t,j)$ if $t<h$, undefined otherwise; in $\beta_3$ the number $j$ is read in
$\Z/s$. Let $\mathcal S=\{1,x,y,x^2,xy,y^2,x^3,x^2y,xy^2,y^3,\top\}$ be the eleven slots of
$\Gr{\C^V}$, with $\deg\top=4$. The $x$\nobreakdash-step sends a slot $u$ of degree at most $2$ to
$xu$ with label $0$ and $x^iy^{3-i}$ to $\top$ with label $i+1$; the $y$\nobreakdash-step sends
such $u$ to $yu$ with label $0$ and $x^iy^{3-i}$ to $\top$ with label $i$; both are undefined at $\top$. On $\Omega=(\mathcal S\times V)\sqcup\Fin e$ let $f_x(u,v)=(u',\beta_c(v))$
if the $x$\nobreakdash-step sends $u$ to $u'$ with label $c$ and $\beta_c(v)$ is defined, and let
$f_x$ be undefined otherwise and on $\Fin e$; define $f_y$ in the same way, and let $\sigma$ be the
permutation $(u,(t,j))\mapsto(u,(t+1,j))$ of $\Omega$ fixing $\Fin e$. For a partial map $f$ of a
finite set $\iota$ let $P_f$ be the $\iota\times\iota$ matrix with $(P_f)_{ik}=1$ if
$f(k)=i$ and $0$ otherwise, and put
\[
T=P_\sigma,\qquad X=I+P_{f_x},\qquad Y=I+P_{f_y}\qquad(\text{over }\Z).
\]
Over $\C$, $P_{f_x},P_{f_y}$ act on $\mathcal S\times V$ as the shifts $\Lx,\Ly$ of $\Gr{\C^V}$
for $B_c=P_{\beta_c}$ and vanish on $\Fin e$. One point $(x^3,(t,j))$ goes to $(\top,(t,j))$
under $X-I$ if $t<h$ and to $0$ otherwise, so $TX$ and $XT$ differ on it exactly when $t$ and
$t+1$ lie on different sides of $h$ in $\Z/s$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.1cm,y=0.62cm,every node/.style={inner sep=2pt,font=\small}]
\node (one) at (0,0) {$1$};
\node (x) at (2,1) {$x$};
\node (y) at (2,-1) {$y$};
\node (xx) at (4,2) {$x^2$};
\node (xy) at (4,0) {$xy$};
\node (yy) at (4,-2) {$y^2$};
\node (x3) at (6,3) {$x^3$};
\node (x2y) at (6,1) {$x^2y$};
\node (xy2) at (6,-1) {$xy^2$};
\node (y3) at (6,-3) {$y^3$};
\node (top) at (9,0) {$\top$};
\foreach \src/\dst in {one/x,x/xx,y/xy,xx/x3,xy/x2y,yy/xy2} \draw[->] (\src) -- (\dst);
\foreach \src/\dst in {one/y,x/xy,y/yy,xx/x2y,xy/xy2,yy/y3} \draw[->,dashed] (\src) -- (\dst);
\draw[->,very thick] (x3) -- node[pos=0.3,above,sloped] {$4$} (top);
\foreach \src/\lab in {x2y/3,xy2/2,y3/1} \draw[->] (\src) -- node[pos=0.3,above,sloped] {$\lab$} (top);
\foreach \src/\lab in {x3/3,x2y/2,xy2/1,y3/0} \draw[->,dashed] (\src) to[bend right=12] node[pos=0.3,below,sloped] {$\lab$} (top);
\end{tikzpicture}
\caption{The eleven slots of $\Gr{\C^V}$, by degree from left to right. Solid arrows are the
$x$\protect\nobreakdash-step and dashed arrows the $y$\protect\nobreakdash-step; an arrow without a number has label
$0$, and the number on an arrow into $\top$ is its label $c$, so that the fibre over $v$ goes to the
fibre over $\beta_c(v)$. The thick arrow is the only one with label $4$: it is defined on
$(x^3,(t,j))$ exactly when $t<h$, which singles out the two exceptional fibres $(x^3,(h-1,j))$ and
$(x^3,(s-1,j))$, $j\in\Fin{\bar m}$, of the proof of \cref{prop:integral-shifts}.}
\end{figure}

\begin{proposition}\label{prop:integral-shifts}
Let $p$ be a prime, $s\ge1$ and $h,e\in\N$. Then the entries of $X$ and $Y$ lie in $\{0,1\}$,
$(X-I)^5=(Y-I)^5=0$, each of $T,X,Y,T^{-1},X^{-1},Y^{-1}$ is totally unimodular and has at most
eleven nonzero entries in each row and in each column, $XY=YX$ and $TY=YT$. If moreover $s=2h$ and
$h\ge1$, then $\rk(TX-XT)\le2\bar m$ over $\Z$.
\end{proposition}

\begin{proof}
Let $f$ be a partial map of a finite set along which a degree $\deg\le D$ rises by one. Then
$P_f^n=P_{f^n}$, $f(k)\ne k$ and $S(I+P_f)S=I-P_f$ for $S=\diag((-1)^{\deg})$. The empty minor
is $1$, and a nonempty square submatrix of $I-P_f$ has a column with at most one nonzero entry, along which we expand, or only columns with
one $1$ and one $-1$, whence rows summing to zero; so $I\pm P_f$ are totally unimodular. Also
$(I+P_f)^{-1}=\sum_{n\le D}(-P_f)^n=SRS$ with $R_{ik}=1$ if $i=f^n(k)$ for some $n$, else $0$. The
rows of $R$ are laminar, as points reached from one point lie on one trajectory; in a nonempty
square submatrix a row of least support is empty, has one entry to expand along, or has two columns that
each other row contains both or neither of, so $R$ is totally unimodular.

On $\Omega$ the slot degree, $0$ on $\Fin e$, rises by one along $f_x,f_y$ and is at most $4$; this
gives the entries, the nilpotence and total unimodularity of $X^{\pm1},Y^{\pm1}$, and
$T^{\pm1}=P_{\sigma^{\pm1}}$. A nonzero entry of $X^{\pm1}$ at $(i,k)$ needs $i=f_x^n(k)$; as the
$\beta_c$ are injective and $\Fin e$ meets only itself, given one of $i,k$ the slot of the other
determines it, so rows and columns have at most $11$ nonzero entries, likewise for $Y^{\pm1}$. Both
orders of the two steps send $x^iy^{2-i}$ to $\top$ with label $i+1$ and a slot of degree at most
$1$ to one slot with label $0$, and $\beta_0=\mathrm{id}$, so $XY=YX$; $f_y$ uses only
$\beta_0,\dots,\beta_3$, which commute with $t\mapsto t+1$, so $TY=YT$. By the paragraph before the
proposition, the columns of $TX-XT=P_{\sigma\circ f_x}-P_{f_x\circ\sigma}$ vanish off the fibres
$(x^3,(h-1,j))$ and $(x^3,(s-1,j))$, distinct as $h\ge1$, so $\rk(TX-XT)\le2\bar m$.
\end{proof}

\begin{proposition}\label{prop:padded-integral}
Let $p$ be a prime, $s,h,e\in\N$ with $s=2h\ge1$ and $2s\le\bar m$, let $K\in\N$ and
$\omega\colon\Fin K\to\Omega$ be a bijection, and for an $\Omega\times\Omega$ matrix $Z$ let
$Z^\omega\in\Mat K\C$ have entries $Z_{\omega(i)\omega(k)}$. Let $M\ge K$,
$T',X',Y'\in\Mat M\C$ with $\comm{T'}{X'}=\comm{T'}{Y'}=0$ and $r\in\N$ with
$\rk(\pad_MT^\omega-T')\le r$, $\rk(\pad_MX^\omega-X')\le r$ and $\rk(\pad_MY^\omega-Y')\le r$.
Then
\[
s\bar m/4-\bar m/2-2025s^2\le6r\GamI,\qquad\GamI=54.5+144(6\cdot27\cdot39600^2).
\]
\end{proposition}

\needspace{4\baselineskip}
\begin{proof}
Over $\C$ write $B_c=P_{\beta_c}$ on $\C^V$, so $B_0=I$, and $U_g=P_{(t,j)\mapsto(t,g\cdot j)}$.

Step 1 (Fourier blocks). Every $W\le\C^V$ satisfies
\[
\tfrac12\min(\dim W,s\bar m-\dim W)\le\ex{B_4}W+6\cdot27\cdot39600^2\textstyle\sum_{c=1}^3\ex{B_c}W+2025s^2.
\]
Let $\zeta^x=e^{2\pi\mathrm ix/s}$ for $x\in\Z/s$, let $\phi(i)=2i$ for $i<h$ and
$\phi(i)=2(i-h)+1$ for $i\ge h$, a bijection of $\Fin s$, and let
$\Phi_{ai}=s^{-1/2}\zeta^{a\phi(i)}$, unitary by geometric summation, and $\mathcal F=\Phi\otimes I_{\bar m}$. The matrices $U_g$ commute with $\mathcal F$, and $B_3\mathcal F=\mathcal FD$ for the block diagonal
unitary $D$ with blocks $D_i=\diag_j(\zeta^{-j\phi(i)})$, since
$\Phi_{a-j,i}=\Phi_{ai}\zeta^{-j\phi(i)}$. Further $B_4=H\otimes I_{\bar m}$ with $H=\diag(1_{t<h})$, so
$\mathcal F^*B_4=(\hat H\otimes I_{\bar m})\mathcal F^*$ with $\hat H=\Phi^*H\Phi$. As $\mathcal F^*$ is injective, $\ex{B_c}W$ equals the
defect of $\mathcal F^*W$ under $I,U_a,U_b,D,\hat H\otimes I_{\bar m}$ respectively, so it suffices to treat
these. For $i,q$ in opposite halves, $\phi(q)-\phi(i)$ is odd, so $w=\zeta^{\phi(q)-\phi(i)}$
satisfies $w^h=-1$ and
\[
\hat H_{iq}=\tfrac1s\textstyle\sum_{n<h}w^n=\dfrac{2z_i/s}{z_i-z_q},\qquad z_i=\zeta^{\phi(i)},
\]
with the $z_i$ distinct. Across the halves, $\hat H$ is the Cauchy matrix $(z_i-z_q)^{-1}$ with rows multiplied by
nonzero numbers, so the argument in the proof of \cref{lem:mixing} gives, for $I\subseteq\Fin s$ meeting
the halves in $\alpha$ and $\beta$ indices, $\bar m\min(\alpha,h-\beta)\le\ex{\hat H\otimes I_{\bar m}}{\VI I}$
and $\bar m\min(\beta,h-\alpha)\le\ex{\hat H\otimes I_{\bar m}}{\VI I}$. By \cref{prop:rigidity} and
\cref{lem:crossing} with $C=27\cdot39600^2$ and $c_0=675s^2$, Step~1 follows once
\eqref{eq:rigidity-hyp} holds for $\mathcal B=\{U_a,U_b,D\}$; these are three distinct block
diagonal unitaries, since $a$ fixes a point that $b$ moves and each moves a point while $D$ is
diagonal.

For a self-adjoint idempotent $P$ with blocks $P_{kl}$ let $\tau_{kl}=\tr P_{kl}$, let
$\varsigma_{kl}$ be the entry sum of $P_{kl}$, and put
$\eta_{kl}=(\varsigma_{kl}-\tau_{kl})/(\bar m(\bar m-1))$, $\theta_{kl}=\tau_{kl}/\bar m-\eta_{kl}$,
$\Pi=\theta\otimes I_{\bar m}+\eta\otimes\mathbf J$ with $\mathbf J$ the all ones matrix, and $Z_P=P-\Pi$. The
blocks of $\Pi$ have the traces and entry sums of those of $P$. A matrix commuting with every
$U_g$ has blocks $\lambda I+\mu\mathbf J$ by double transitivity of $\SL3{\Fp p}$ on $\Pl p$, so
its trace inner product with $Z_P$ vanishes. Applying \cref{prop:two-generators} to the isometric
representation $L\mapsto U_gLU_g^*$ on Hilbert--Schmidt space, and using $U_g\Pi=\Pi U_g$ and $38404\le39600$,
\[
\hs{Z_P}\le39600^2\bigl(\hs{\comm{U_a}P}+\hs{\comm{U_b}P}\bigr).
\]
Entries of $P$ have modulus at most $1$, so $\abs{\tau_{kl}}\le\bar m$;
$\abs{\varsigma_{kl}}=\abs{\langle\mathbf1_k,P\mathbf1_l\rangle}\le\bar m$ for the block
indicators of norm $\sqrt{\bar m}$. Hence $\abs{\eta_{kl}}\le2/(\bar m-1)$ and, as $\bar m\ge2$,
$\nrm{\eta\otimes\mathbf J}_2\le4s$ and $\nrm{\diag(\eta_{kk})\otimes I_{\bar m}}_2\le\sqrt{8s}\le3s$. Now
$P-\sum_k(\tau_{kk}/\bar m)\Pb k=Z_P+\theta^\circ\otimes I_{\bar m}-\diag(\eta_{kk})\otimes I_{\bar m}+\eta\otimes\mathbf J$
with $\theta^\circ$ the off-diagonal part of $\theta$. For $k\ne l$ and $w=\zeta^{\phi(l)-\phi(k)}\ne1$,
\[
\hs{D_k-D_l}=\textstyle\sum_{j<\bar m}\abs{1-w^j}^2=2\bar m-2\operatorname{Re}\sum_{j<\bar m}w^j\ge2\bar m-2s\ge\bar m,
\]
because $\sum_{j<\bar m}w^j=\sum_{j<\bar m'}w^j$ with $\bar m'<s$ the remainder of $\bar m$ by $s$.
The $(k,l)$ block of $\comm D{\theta\otimes I_{\bar m}}$ is $\theta_{kl}(D_k-D_l)$, so
$\nrm{\theta^\circ\otimes I_{\bar m}}_2\le\nrm{\comm D{\theta\otimes I_{\bar m}}}_2$, and from
$\comm D{\theta\otimes I_{\bar m}}=\comm DP-\comm D{Z_P}-\comm D{\eta\otimes\mathbf J}$ and
$\nrm{\comm DL}_2\le2\nrm L_2$ we get $\nrm{\theta^\circ\otimes I_{\bar m}}_2\le\nrm{\comm DP}_2+2\nrm{Z_P}_2+8s$.
Altogether $\nrm{P-\sum_k(\tau_{kk}/\bar m)\Pb k}_2\le3\nrm{Z_P}_2+\nrm{\comm DP}_2+15s$, and
$(x+y+z)^2\le3(x^2+y^2+z^2)$ gives \eqref{eq:rigidity-hyp} with $C=27\cdot39600^2$ and
$c_0=675s^2$.

Step 2. Apply \eqref{eq:encoding-poly} (proof of \cref{thm:rational}) with $b=1$, $\C^V$, the shift $A$ of $\C^V$ by
$t\mapsto t+1$, the $B_c$ and $\psi(z)=(z-1)(1+(z-1)^5)$ of degree $6$, where the map $j$ of \eqref{eq:encoding-poly} extends by zero
on $\Fin e$, transports by $\omega$ and pads to $M$, and $q$ restricts; then $qj=1$ and
$(\pad_MT^\omega)j=j\diag A$. An eigenvector of $A$ is determined on the fibre $t=0$, and $A$ is
invertible, so $m_A=\bar m$. For the projection $Q$ onto the appended coordinates,
$\pad_MX^\omega=G+Q$ with $G=j(I+\Lx)q$, $Q^2=Q$, $GQ=QG=0$, hence $(G+Q)^{n+1}=G^{n+1}+Q$; as
$\psi(0)=\psi(1)=0$, $\psi(G+Q)=\psi(G)=j\Lx q$ by \cref{def:pad}(iv) and $\Lx^5=0$, and
likewise for $Y$. Step~1 gives \eqref{eq:five-hyp} with $\gamma=6\cdot27\cdot39600^2$,
$c_1=2025s^2$ and $\dim\C^V=s\bar m$.
\end{proof}

\begin{proof}[Proof of \cref{thm:integer}]
With $c=\ceilN{1/\delta}$ we have $s=2(c+4)\ge8$ and $s\delta\ge2$, since $c\delta\ge1$. Let
$Q_0=\fl{K/(44s)}\ge129600s$ and $x_0=\fl{\sqrt{Q_0}}\ge2$, and choose by Bertrand's theorem a prime
$p$ with $\fl{x_0/2}<p\le2\fl{x_0/2}$. Then $p\le x_0$ and $x_0+1\le2p$, so $\bar m\le2Q_0$ and
$Q_0<(x_0+1)^2\le4p^2<4\bar m$, whence $22s\bar m\le K<44s(Q_0+1)\le176s\bar m$ and
$32400s\le\bar m$. Take $h=s/2$ and $e=K-11s\bar m$, so $\card\Omega=K$, and transport the triple of
\cref{prop:integral-shifts} to $\Fin K$ by a bijection $\omega$; $\rk\comm TX\le2\bar m\le s\delta\bar m\le\delta K$. Given $F,n',T',X',Y'$,
let $M=\max(K,n')$ and $r$ the maximum of the three distances. By
\cref{def:pad}(i) the padded $T',X',Y'$ satisfy the two commutations, and
\cref{lem:specialisation}, applied to the padded rational images of $T,X,Y$ and the pairs
$(0,1),(0,2)$, yields complex $T'',X'',Y''$ to which \cref{prop:padded-integral} applies with
this $r$. As $s\ge8$ and $\bar m\ge32400s$, both $\bar m/2$ and $2025s^2$ are at most
$s\bar m/16$, so $s\bar m/8\le6r\GamI$ and $K<176s\bar m\le8448\GamI r\le\cJ r$, that is, $r\ge K/\cJ$.
\end{proof}

\section{Arity, abelian Lie algebras and group presentations}\label{sec:groups}


Throughout, $\cD=644\cdot10^{13}$. The pair theorem \cite[Theorem~1.1]{LiPairs}, declaration
\texttt{R0087} of batch \texttt{B0038}, gives for every $\varepsilon>0$ a $\delta>0$ such that for
every field $F'$, every $n$ and all $A,B\in\Mat n{F'}$ with $\rk\comm AB<\delta n$ there are commuting
$A',B'\in\Mat n{F'}$ with $\rk(A-A'),\rk(B-B')<\varepsilon n$, and $A'$, $B'$ units where $A$, $B$
are. For a field $F$ and $k\in\N$ consider three properties: for every real $\varepsilon>0$ there
is a real $\delta>0$ such that for every $n\in\N$ and all $A_0,\dots,A_{k-1}\in\Mat nF$ with
$\rk\comm{A_i}{A_j}<\delta n$ for all $i,j$, units in (U) and (V), the following holds.
\begin{enumerate}
\item[(S)] There are pairwise commuting $B_0,\dots,B_{k-1}\in\Mat nF$ with
$\rk(A_i-B_i)<\varepsilon n$ for all $i$.
\item[(U)] There are pairwise commuting units $B_0,\dots,B_{k-1}\in\Mat nF$ with
$\rk(A_i-B_i)<\varepsilon n$ for all $i$.
\item[(V)] There are $n'\in\N$ and pairwise commuting $B_0,\dots,B_{k-1}\in\Mat{n'}F$ with
$\pd{A_i}{B_i}<\varepsilon n$ for all $i$.
\end{enumerate}

\begin{corollary}\label{cor:abelian-lie}
Let $F$ be a field of characteristic zero.
\begin{enumerate}[label=(\alph*)]
\item Let $k\in\N$ with $k\ge3$ and $\delta>0$ real. There are $n\in\N$ and
$A_0,\dots,A_{k-1}\in\Mat nF$ with $n>0$, every $A_i$ a unit and $\rk\comm{A_i}{A_j}<\delta n$ for
all $i,j$, such that for every $n'\in\N$ and all $B_0,\dots,B_{k-1}\in\Mat{n'}F$ with
$B_iB_j=B_jB_i$ for all $i,j$ there is $i$ with $\pd{A_i}{B_i}\ge n/\cD$.
\item Let $k\in\N$ with $k\ge3$ and $\eta>0$ real. There are $n\in\N$ and an $F$-linear map
$f\colon F^k\to\Mat nF$ with $n>0$, $f(e_i)$ a unit for every standard basis vector $e_i$ and
$\rk\comm{f(x)}{f(y)}<\eta n$ for all $x,y\in F^k$, such that for every $n'\in\N$ and every
$F$-linear map $g\colon F^k\to\Mat{n'}F$ with $g(x)g(y)=g(y)g(x)$ for all $x,y$ there is $i$ with
$\pd{f(e_i)}{g(e_i)}\ge n/\cD$ and $\pd{f(e_i)}{g(e_i)}\ge\min(n,n')/\cD$.
\item For every $k\in\N$, each of the properties (S), (U) and (V) holds for $F$ and $k$ if and
only if $k\le2$.
\item Let $\delta>0$ be real. There are $n\in\N$ with $n>0$ and units $T,X,Y\in\Mat nF$ with
$\rk(TXT^{-1}X^{-1}-I)<\delta n$ and $TYT^{-1}Y^{-1}=I$ such that for every $n'\in\N$ and all
$T',X',Y'\in\Mat{n'}F$ with $T'X'=X'T'$ and $T'Y'=Y'T'$,
$\max\{\pd T{T'},\pd X{X'},\pd Y{Y'}\}\ge n/\cD$.
\end{enumerate}
\end{corollary}

Bachner \cite[Section~2.1, pp.~5--6]{BachnerLie} tests linear maps on all vectors and divides
flexible distances by the smaller positive size. He passes from a basis to all elements of a
finite-dimensional Lie algebra by linearity, at the cost of a factor $k^2$ in the defect and $k$ in
the distance, where $k$ is the dimension; the proof of part (b) follows this passage.

\begin{proof}
(a) Choose a prime $p\ge\ceilN{2/(11\delta)}+5$, so $p$ is odd and $2<11\delta(p-1)$, and map the
triple $T,X,Y$ of \cref{thm:rational} for $p$ into $F$. Put $(A_0,A_1,A_2)=(T,X,Y)$ and $A_i=I$ for
$i\ge3$, units of size $n=11(p-1)m>0$, $m=p^2+p$. The only nonzero commutators are $\pm\comm TX$,
of rank at most $2m<\delta n$, as rank does not grow under a field map; and \cref{thm:rational}
applied to commuting $B_0,B_1,B_2$ gives the separation.

(b) Take the family of part (a) for $\delta=\eta/k^2$ and $f(x)=\sum_ix_iA_i$. Then
$\comm{f(x)}{f(y)}=\sum_{i,j}x_iy_j\comm{A_i}{A_j}$; a scalar multiple has at most the rank of the
matrix, so \cref{def:pad}(iii) bounds its rank by $\sum_{i,j}\rk\comm{A_i}{A_j}<k^2\cdot\eta n/k^2$.
For $g$ as stated the matrices $g(e_i)$ commute, and part (a) gives $i$ with
$\pd{A_i}{g(e_i)}\ge n/\cD\ge\min(n,n')/\cD$.

(c) Let $k\ge3$. Take $\varepsilon=1/\cD$ and the family of part (a) for the $\delta$ that the
property provides; a repair as in (S), (U) or (V) contradicts its separation, since
$\pd{A_i}{B_i}=\rk(A_i-B_i)$ at equal sizes by \cref{def:pad}(i). Let $k\le2$ and $\varepsilon>0$.
For $k\le1$ take $\delta=1$ and $B_i=A_i$; for $k=1$ the hypothesis $0=\rk\comm{A_0}{A_0}<n$ gives
$n>0$, so $\rk(A_0-B_0)=0<\varepsilon n$. For $k=2$ the pair theorem gives $\delta$ and commuting
$B_0,B_1$ of size $n$, units where $A_0,A_1$ are. This proves (S) and (U), and (V) with $n'=n$.

(d) Take $p$ and the units $T,X,Y$ over $F$ as in (a). Then $TXT^{-1}X^{-1}-I=\comm TXT^{-1}X^{-1}$
has rank at most $2m<\delta n$, $TY=YT$ gives $TYT^{-1}Y^{-1}=I$, and \cref{thm:rational} gives the separation.
\end{proof}

\begin{theorem}\label{thm:presentation}
Let $F$ be a field of characteristic zero and $k\ge3$. Let $S$ be a small finite set and
$\mathcal R$ a finite set of elements of the free group $\FreeGrp S$ such that $\pres S{\mathcal R}$
is isomorphic to $\Z^k$. There is a real $\varepsilon>0$ such that for every real $\delta>0$ there
are $n\in\N$ with $n>0$ and $A\colon S\to\GL nF$ with $\rk(w(A)-I)<\delta n$ for every
$w\in\mathcal R$, such that for every $n'\in\N$ and every $B\colon S\to\GL{n'}F$ with $w(B)=I$ for
every $w\in\mathcal R$ there is $s\in S$ with $\pd{A_s}{B_s}\ge\varepsilon n$. Here $w(A)$ is the
image of $w$ under the homomorphism $\FreeGrp S\to\GL nF$ extending $A$.
\end{theorem}

A \emph{bi-invariant distance} on a group $G$ is a map $d\colon G\times G\to\N$ with $d(u,u)=0$,
$d(u,v)=d(v,u)$, $d(u,w)\le d(u,v)+d(v,w)$ and $d(xu,xv)=d(u,v)=d(ux,vx)$ for all
$u,v,w,x\in G$. On $\GL MF$ the map $d(u,v)=\rk(u-v)$ is one, by \cref{def:pad}(iii) and
since multiplication by a unit preserves rank. A signed word over $S$ is a list $L$ of
letters $(s,\beta)$ with $s\in S$ and $\beta\in\{1,-1\}$; for $f\colon S\to G$, $L(f)$ is the
product of the $f(s)^\beta$ in the order of $L$, and $\card L$ is its length. An element $w$ of
$\FreeGrp S$ is identified with its reduced word, so that $w(f)$ is as in \cref{thm:presentation}.
For $e\in\Z^k$ put $\nrm e_1=\sum_i\abs{e_i}$, and for $a_0,\dots,a_{k-1}\in G$ put
$N(e)=a_0^{e_0}a_1^{e_1}\cdots a_{k-1}^{e_{k-1}}$. Given $v\colon S\to\Z^k$, the signed sum
$\sigma(L)\in\Z^k$ and the word constant $K(L)\in\N$ are defined by $\sigma(\varnothing)=0$,
$K(\varnothing)=0$ and
\[
\sigma\bigl((s,\beta)L\bigr)=\beta v_s+\sigma(L),\qquad
K\bigl((s,\beta)L\bigr)=K(L)+\nrm{v_s}_1^2+\nrm{v_s}_1\nrm{\sigma(L)}_1 .
\]

\needspace{4\baselineskip}
\begin{proof}[Proof of \cref{thm:presentation}]
Let $\psi\colon\pres S{\mathcal R}\to\Z^k$ be the given isomorphism and $\bar w$ the class of
$w\in\FreeGrp S$.

Step 1 (words). Let $d$ be a bi-invariant distance on $G$ and $a_0,\dots,a_{k-1}\in G$ with
$d(a_ia_j,a_ja_i)\le c$ for all $i,j$. Then for $v\colon S\to\Z^k$, signed words $L$ and
$f,g\colon S\to G$ with $d(f(s),g(s))\le D$ for all $s$,
\[
\text{(W1)}\ \ d\bigl(L(N\circ v),N(\sigma(L))\bigr)\le K(L)\,c,\qquad
\text{(W2)}\ \ d\bigl(L(f),L(g)\bigr)\le\card L\,D .
\]
Bi-invariance gives $d(g^xh^y,h^yg^x)\le\abs x\abs y\,d(gh,hg)$ for $x,y\in\Z$; moving
$a_0^{e'_0}$ past the tail of $N(e)$ and inducting on $k$ gives
$d(N(e)N(e'),N(e+e'))\le\nrm e_1\nrm{e'}_1c$, and with $(-e,e)$,
$d(N(e)^{-1},N(-e))\le\nrm e_1^2c$. Induction on $L$ gives (W1), the two costs being those of
the recursion for $K$, and (W2), using $d(u^{-1},v^{-1})=d(u,v)$.

Step 2 (choices). Put $v_s=\psi(\bar s)$. The maps $w\mapsto\psi(\bar w)$ and
$w\mapsto w(s\mapsto\psi(\bar s))$ are homomorphisms on $\FreeGrp S$ that agree on $S$, so
$\psi(\bar w)=\sigma(w)$. Choose $w_i\in\FreeGrp S$ with $\psi(\bar w_i)=e_i$, the $i$-th standard
vector; then $\sigma(w_i)=e_i$, $\sigma(r)=0$ for $r\in\mathcal R$, and $S\ne\varnothing$, as
$\sigma(w_0)\ne0$. Let $K$ be the largest of the numbers $K(r)$, $r\in\mathcal R$, and $K(w_i)$,
let $W$ be the largest length of the $w_i$, put $Q=10^{16}$ and $\varepsilon=1/(4Q(2W+1))$.

Step 3 (the assignment). Part (a) of \cref{cor:abelian-lie} for $\delta=1/(P_0+1)$, with $c$ the
largest of the ranks $\rk\comm{a_i}{a_j}$, so that $(P_0+1)c<n$, and $n/\cD\ge n/Q$ give for every
$P_0\in\N$ some $n,c\in\N$ and $a_0,\dots,a_{k-1}\in\GL nF$ with
\begin{equation}\label{eq:far-units}
\begin{gathered}
n>0,\qquad P_0c\le n,\qquad\rk(a_ia_j-a_ja_i)\le c\ \text{ for all }i,j,\\
\text{for every $n'\in\N$ and all pairwise commuting $B_0,\dots,B_{k-1}\in\Mat{n'}F$ some $i$ has }
\pd{a_i}{B_i}\ge n/10^{16}.
\end{gathered}
\end{equation}
Given $\delta>0$, apply \eqref{eq:far-units} with $P_0=\ceilN{K/\delta}+4QK+1$. Then
$Kc\le n/(4Q)$, as $4QKc\le P_0c\le n$, and $Kc<\delta n$: trivially if $c=0$, and otherwise
$Kc\le\delta\ceilN{K/\delta}c<\delta P_0c\le\delta n$. Put $A_s=N(v_s)$. For
$r\in\mathcal R$, (W1) with $\sigma(r)=0$ and $N(0)=I$ gives $\rk(r(A)-I)\le Kc<\delta n$.

Step 4 (comparison). Let $B\colon S\to\GL{n'}F$ satisfy $r(B)=I$ for all $r\in\mathcal R$, suppose
$\rho=\max_s\pd{A_s}{B_s}<\varepsilon n$, and put $M=\max(n,n')$. Comparing the ranks $n$ and $n'$
of $\pad_MA_s$ and $\pad_MB_s$ by \cref{def:pad}(i),(iii) gives $M-\min(n,n')\le\rho$. The identity
extension $E(X)=\pad_MX+I-\pad_MI$ is multiplicative and sends $I$ to $I$, so $E(x(A))=x(E\circ A)$
for $x\in\FreeGrp S$, likewise for $B$. As $\pad_MI_n-\pad_MI_{n'}$ is diagonal with at most
$M-\min(n,n')$ nonzero entries, $\rk(E(A_s)-E(B_s))\le2\rho$, and by (W2)
$\rk\bigl(E(x(A))-E(x(B))\bigr)\le2\card x\rho$.

The matrices $b_i=E(w_i(B))$ commute pairwise, since $w_i(B)$ is the image of $\psi^{-1}(e_i)$
under the homomorphism $\pres S{\mathcal R}\to\GL{n'}F$ induced by $B$. By (W1) with
$\sigma(w_i)=e_i$ and $N(e_i)=a_i$, $\rk(a_i-w_i(A))\le Kc$. By \eqref{eq:far-units} and
\cref{def:pad}(ii) some $i$ has $n/Q\le\rk(\pad_Ma_i-b_i)$, where
\[
\pad_Ma_i-b_i=(\pad_MI_n-I_M)+\pad_M\bigl(a_i-w_i(A)\bigr)+\bigl(E(w_i(A))-E(w_i(B))\bigr)
\]
has rank at most $\rho+Kc+2W\rho$. Hence $n/Q\le(2W+1)\rho+Kc<n/(4Q)+n/(4Q)$, which is impossible
as $n>0$. So some $s$ has $\pd{A_s}{B_s}\ge\varepsilon n$.
\end{proof}

The relations $u_iv_i=v_iu_i=1$ together with all commutators are treated in the same way: for
$F$ of characteristic zero, $k\ge3$ and $\delta>0$ there are $n>0$ and $U_i,V_i\in\Mat nF$,
$i\in\Fin k$, with every commutator of two of these $2k$ matrices of rank below $\delta n$ and
$U_iV_i=V_iU_i=I$, such that for every $m\in\N$ and all pairwise commuting $U'_i,V'_i\in\Mat mF$
with $U'_iV'_i=V'_iU'_i=I$ some $i$ has $\pd{U_i}{U'_i}\ge n/\cD$. Take $U_i=A_i$ and
$V_i=A_i^{-1}$ for the units of part (a) of \cref{cor:abelian-lie}; multiplication on the left and
right by units, as in $\comm U{V^{-1}}=V^{-1}\comm VUV^{-1}$, bounds every commutator by some
$\rk\comm{A_i}{A_j}$, and part (a) applies to the commuting $U'_i$.

For the uniform test over all pairs of group elements over an algebraically closed field $F'$,
R0401 of batch B0163 \cite[R0401, \texttt{Statements/Main.lean}, line~45]{clareB0163} and Li
\cite[Theorem~B(1), p.~2]{LiUniform} state that for a finitely generated abelian group $G$, every
map $f\colon G\to\GL d{F'}$ with $\rk(f(x+y)-f(x)f(y))\le q$ for all $x,y\in G$ has a homomorphism
$\rho$ with $\rk(f(x)-\rho(x))\le148616q$ for all $x\in G$.
In \cref{thm:presentation} only the finitely many relators are tested.

\section{Presentations and Krull dimension}\label{sec:algebra}


By \cite[R0261, \texttt{Statements/Main.lean}, line~55]{clareB0112}, for every field $F$, every
finite presentation of a quotient of $F[x,y]$ and every $\varepsilon>0$ there is $\delta>0$ such
that relation ranks below $\delta n$ at size $n\ge1$ give an exact solution of some size $m$
with $1\le m\le n$, $n-m<\varepsilon n$ and padded errors below $\varepsilon n$.

For $x\in\FreeAlg Fg$ and elements $A_0,\dots,A_{g-1}$ of an $F$-algebra, $x(A)$ is the
image of $x$ under the $F$-algebra map sending $x_i$ to $A_i$, and $x(0)\in F$ is its constant term.

\begin{definition}\label{def:obstruction}
Let $F$ be a field and $R$ a commutative $F$-algebra, both in the same universe. We say that
$\Obs FR$ holds if for all $g,r\in\N$, all $P_0,\dots,P_{r-1}\in\FreeAlg Fg$ and every surjective
$F$-algebra map $\phi\colon\FreeAlg Fg\to R$ whose kernel equals the two-sided ideal generated by
$P_0,\dots,P_{r-1}$, there is a real $\varepsilon>0$ such that for every real $\delta>0$ there are
$n\in\N$ and $A_0,\dots,A_{g-1}\in\Mat nF$ with $n>0$ and $\rk P_j(A)<\delta n$ for every $j$, such
that for every $m\in\N$ and all $B_0,\dots,B_{g-1}\in\Mat mF$ with $P_j(B)=0$ for every $j$ there is
$i$ with $\pd{A_i}{B_i}\ge\varepsilon n$.
\end{definition}

The property $\Obs FR$ concerns every finite presentation of $R$ at once: the generators, the
relations and the surjection $\phi$ are arbitrary, and $\varepsilon$ may depend on them. It is
therefore not a statement about one fixed polynomial presentation, such as the generators $t_i$ of
$F[t_0,\dots,t_{k-1}]$ with the commutators as relations. The proofs below pass from an arbitrary
presentation to such a fixed one through lifts $q_i$ of chosen elements of $R$, and the constants of
\cref{lem:polynomial-errors} for these lifts enter $\varepsilon$.

\begin{theorem}\label{thm:algebra}
\begin{enumerate}[label=(\arabic*)]
\item For every field $F$ of characteristic zero and every $k\ge3$, $\Obs F{F[t_0,\dots,t_{k-1}]}$
holds.
\item For every small commutative $\C$-algebra $R$ of finite type with $\kdim R\ge3$, $\Obs\C R$
holds.
\end{enumerate}
\end{theorem}

In both proofs an exact solution $B$ yields commuting matrices $q_i(B)$, and padding moves constant
terms: by \cref{lem:polynomial-errors}(c), $x(\pad_MA)-\pad_Mx(A)=x(0)(I-\pad_MI_n)$. All lifts
$q_i$ are therefore centred, $q_i(0)=0$.

For $k\in\N$ let $\mathcal C_k$ be the two-sided ideal of $\FreeAlg Fk$ generated by the
commutators $x_ax_b-x_bx_a$.

\begin{lemma}\label{lem:polynomial-errors}
Let $F$ be a field and $g,k\in\N$. (a) For $G\subseteq\FreeAlg Fk$ and $x$ in the two-sided ideal
generated by $G$ there is $C\in\N$ such that for all $M,\varrho\in\N$ and
$\zeta_0,\dots,\zeta_{k-1}\in\Mat MF$ with $\rk y(\zeta)\le\varrho$ for every $y\in G$ we have
$\rk x(\zeta)\le C\varrho$. (b) For $x\in\FreeAlg Fg$ there is $L\in\N$ such that for all $M,u\in\N$
and $A,B\in\Mat MF^g$ with $\rk(A_l-B_l)\le u$ for every $l$ we have $\rk(x(A)-x(B))\le Lu$.
(c) If $n\le M$, $A\in\Mat nF^g$ and $x\in\FreeAlg Fg$, then
\[
x(\pad_MA_0,\dots,\pad_MA_{g-1})=\pad_Mx(A)+x(0)(I-\pad_MI_n).
\]
(d) If $c\in F^k$, $x\in\FreeAlg Fk$ and $x(t_0-c_0,\dots,t_{k-1}-c_{k-1})=0$ in
$F[t_0,\dots,t_{k-1}]$, then $x\in\mathcal C_k$.
\end{lemma}

\begin{proof}
(c) The matrix $E=I-\pad_MI_n$ satisfies $\pad_MX\cdot E=E\cdot\pad_MX=0$ and $E^2=E$ by
\cref{def:pad}(i), and $aI=\pad_M(aI_n)+aE$ for scalars $a$. Hence both sides of (c) are
$F$-algebra maps of $x$, and they agree on the generators $x_l$, as $x_l(0)=0$; so they are equal.

Parts (a) and (b) follow by induction on the generation of the ideal and on free expressions,
using $\rk(XY)\le\min(\rk X,\rk Y)$, $XY-X'Y'=(X-X')Y+X'(Y-Y')$ and \cref{def:pad}(iii). For (d), induction on
$y$ and then on $x$ with $u(vw)-(vw)u=(uv-vu)w+v(uw-wu)$ gives $x_ay-yx_a\in\mathcal C_k$ and
$xy-yx\in\mathcal C_k$. So $Q=\FreeAlg Fk/\mathcal C_k$ is commutative, and $\beta\colon F[t]\to Q$,
$t_i\mapsto x_i+c_i$, composed with $x_i\mapsto t_i-c_i$ is the quotient map; hence $x$ has class
$\beta(0)=0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:algebra}(1)]
Let $\phi$ and $P$ be as in \cref{def:obstruction}. Choose $\tilde q_i$ with $\phi(\tilde q_i)=t_i$
and put $c_i=\tilde q_i(0)$, $q_i=\tilde q_i-c_i$, so $\phi(q_i)=t_i-c_i$. As
$\psi\colon x_i\mapsto t_i-c_i$ maps $\FreeAlg Fk$ onto $F[t_0,\dots,t_{k-1}]$, there is
$\Theta\colon\FreeAlg Fg\to\FreeAlg Fk$ with $\psi\Theta=\phi$, and \cref{lem:polynomial-errors}(d)
puts $\Theta(P_j)$ and $\Theta(q_i)-x_i$ in $\mathcal C_k$. Let $K\in\N$ be a common bound for
chosen witnesses $C$ of \cref{lem:polynomial-errors}(a) for these elements, $L\in\N$ one for chosen
witnesses of (b) for the $q_i$, and $\varepsilon=1/(2\cdot10^{16}(L+1))$. Given $\delta$,
\eqref{eq:far-units} with $P_0=\ceilN{K/\delta}+4\cdot10^{16}K+1$ gives $n>0$, $c\in\N$ and
$a\in\GL nF^k$ with $P_0c\le n$, $\rk\comm{a_i}{a_j}\le c$ and separation $n/10^{16}$ from
commuting tuples; as in Step~3 of the proof of \cref{thm:presentation}, $Kc<\delta n$ and
$Kc\le n/(4\cdot10^{16})$. Put $A_l=\Theta(x_l)(a)$; then $\rk P_j(A)=\rk\Theta(P_j)(a)\le Kc$.

Let $B\in\Mat{n'}F^g$ with $P_j(B)=0$ for all $j$, and suppose that $\rho$, the largest of $0$ and
the $\pd{A_l}{B_l}$, satisfies $\rho<\varepsilon n$. The $C_i=q_i(B)$ commute, as
$\comm{q_i}{q_{i'}}\in\ker\phi$. With $M=\max(n,n')$, \cref{lem:polynomial-errors}(c) and
$q_i(0)=0$ give
\[
\pad_Ma_i-\pad_MC_i=-\pad_M\bigl((\Theta(q_i)-x_i)(a)\bigr)+q_i(\pad_MA)-q_i(\pad_MB),
\]
of rank at most $Kc+L\rho<n/(4\cdot10^{16})+n/(2\cdot10^{16})<n/10^{16}$; by
\cref{def:pad}(i),(ii) this contradicts the choice of $a$.
\end{proof}

\begin{proof}[Proof of \cref{thm:algebra}(2)]
Let $R$, $P$ and $\phi$ be as in \cref{def:obstruction} with $F=\C$. For $c\in\N$ write $\C\langle z,t\rangle$ for the free algebra on the letters
$z,t_0,\dots,t_{c-1}$. For $D\in\FreeAlg\C c$ let $D(t)\in\C\langle z,t\rangle$ and
$D^{\mathrm{ab}}\in\C[t_0,\dots,t_{c-1}]$ be its images under $x_i\mapsto t_i$, and $\mathcal I_D$ the two-sided ideal of $\C\langle z,t\rangle$ generated by
the commutators of two letters and by $D(t)z-1$.

Step 1 (a model with one denominator). There are $c\ge3$, $b\ge1$, $D\in\FreeAlg\C c$ with
$D^{\mathrm{ab}}\ne0$, $\Lambda_0,\dots,\Lambda_{g-1}\in\Mat b{\C\langle z,t\rangle}$ and
$q_0,\dots,q_{c-1}\in\FreeAlg\C g$ with $q_i(0)=0$ such that all entries of $q_i(\Lambda)-t_iI_b$,
and of $x(\Lambda)$ whenever $\phi(x)=0$, lie in $\mathcal I_D$.

Let $\mathfrak p$ be the bottom prime of a chain of primes of length $3$; then $R_0=R/\mathfrak p$ is a
domain with $\kdim R_0\ge3$, and Noether normalisation gives an injective finite $\C$-algebra map
$\eta\colon S=\C[t_0,\dots,t_{c-1}]\to R_0$, where $c=\kdim S\ge3$ since contraction of primes along an
integral extension is strictly monotone. Lift each $\eta(t_i)$ through the surjection
$\FreeAlg\C g\to R\to R_0$ to $\tilde q_i$, put $q_i=\tilde q_i-\tilde q_i(0)$ and compose $\eta$ with the automorphism
$t_i\mapsto t_i-\tilde q_i(0)$ of $S$, so that $\phi(q_i)\bmod\mathfrak p=\eta(t_i)$. Localising
$R_0$ at $\eta(S\setminus0)$ gives a nonzero algebra $\mathcal B\supseteq R_0$ of finite dimension
$b\ge1$ over $\mathcal K=\Frac S$, and left multiplication in a basis gives a ring map
$\Theta\colon R\to\Mat b{\mathcal K}$ with $\Theta(y)=sI_b$ whenever $y\bmod\mathfrak p=\eta(s)$. Let
$D_0\in S\setminus0$ be the product of the denominators of all entries of all $\Theta(\phi(x_l))$,
write these entries as $\nu D_0^{-1}$ with $\nu\in S$, lift $\nu$ and $D_0$ to $\tilde\nu$ and $D$
with $\tilde\nu^{\mathrm{ab}}=\nu$, $D^{\mathrm{ab}}=D_0$, and give $\Lambda_l$ the entries
$\tilde\nu(t)z$. The map $\epsilon\colon\C\langle z,t\rangle\to\mathcal K$, $z\mapsto D_0^{-1}$,
$t_i\mapsto t_i$, satisfies $\epsilon(x(\Lambda))=\Theta(\phi(x))$ entrywise, which is $0$ if
$\phi(x)=0$ and equals $\epsilon(t_iI_b)$ if $x=q_i$. It remains to show
$\ker\epsilon\subseteq\mathcal I_D$. Let $\epsilon(y)=0$ and let $f=\sum_{j=0}^la_jz^j$, with
$a_j\in S$, be the abelianisation of $y$ in $S[z]$, so that $f(D_0^{-1})=\epsilon(y)=0$. Then
\[
D_0^lf-\sum_{j=0}^la_jD_0^{l-j}=\sum_{j=0}^la_jD_0^{l-j}\bigl((D_0z)^j-1\bigr)\in(D_0z-1),
\]
and evaluation at $z=D_0^{-1}$ shows that the scalar $\sum_ja_jD_0^{l-j}$ is $0$. Hence
$D_0^lf\in(D_0z-1)$ and $f=-((D_0z)^l-1)f+z^lD_0^lf=a(D_0z-1)$ for some $a\in S[z]$. For a
lift $a'$ of $a$, $y-a'(D(t)z-1)\in\mathcal C_{c+1}\subseteq\mathcal I_D$ by
\cref{lem:polynomial-errors}(d), so $y\in\mathcal I_D$.

Step 2 (admissible evaluations). Let $p\ge5$ be a prime, $s=p-1$, $m=p^2+p$,
$V=\C^{\Fin s\times\Fin m}$, $A$ and $B_0,\dots,B_4$ as in \cref{lem:mixing}, $\Lx,\Ly$ the shifts on
$\Gr V$ of \cref{prop:encoding}, and let $\diag A$ act by $A$ on every slot of $\Gr V$.
\begin{enumerate}[label=(\roman*)]
\item For $x\in\mathcal I_D$ there is $C\in\N$ with $\rk x(\Delta',\tau)\le C\varrho$ for all
$M,\varrho\in\N$, $\tau\in\Mat M\C^c$ and $\Delta'\in\Mat M\C$ with $D(\tau)\Delta'=\Delta'D(\tau)=I$
and $\rk\comm{\tau_a}{\tau_{a'}}\le\varrho$ for all $a,a'$.
\item There are $\gamma_0,\dots,\gamma_{c-1}\in\C$ with
$D^{\mathrm{ab}}(t+\gamma_0,\gamma_1,\dots,\gamma_{c-1})\ne0$ for every $t\in\N$.
\item For such $\gamma$, the endomorphisms $\tau_0=\diag A+\gamma_0$, $\tau_1=\gamma_1+\Lx$,
$\tau_2=\gamma_2+\Ly$ and $\tau_i=\gamma_i$ ($3\le i<c$) of $\Gr V$ satisfy
$\rk\comm{\tau_a}{\tau_{a'}}\le2m$, and $D(\tau)$ is invertible.
\end{enumerate}
For (i), $x_iD-Dx_i\in\mathcal C_c$ and
$\comm{\Delta'}{\tau_i}=\Delta'\comm{\tau_i}{D(\tau)}\Delta'$, so \cref{lem:polynomial-errors}(a)
bounds every generator of $\mathcal I_D$ at $(\Delta',\tau)$ by a multiple of $\varrho$, and then
$x$. For (ii), choose $\gamma_1,\dots,\gamma_{c-1}$ where the leading coefficient of
$D^{\mathrm{ab}}$ in $t_0$ does not vanish, and $\gamma_0=\mathrm iu$ with $u\in\R$ not the
imaginary part of a root of the resulting polynomial in $t_0$. For (iii), scalars cancel and the
only nonzero commutator is $\comm{\diag A}\Lx$, of rank $2m$ (\cref{prop:encoding} and the proof of
\cref{thm:rational}). Each $\tau_i$ is $\diag g_i$, with $g_0=A+\gamma_0$ and $g_i=\gamma_i$
otherwise, plus a map raising slot degree, so by induction $D(\tau)-\diag D(g)$ raises degree,
while $D(g)$ acts on block $a$ of $V$ by $D^{\mathrm{ab}}(a+1+\gamma_0,\gamma_1,\dots)\ne0$. In the
slots of least degree where $v\ne0$, $D(\tau)v$ agrees with $D(g)v\ne0$; so $D(\tau)$ is injective.

Step 3 (the shifted estimate). Let $N=11sm$ and identify $\Gr V$ with $\C^N$ as in the proof of
\cref{thm:rational}; for an endomorphism $Y$ of $\Gr V$ and $b\ge1$ let $Y^{[b]}\in\Mat{bN}\C$ be the
block diagonal matrix with $b$ blocks $Y$, flattened by $(k,a)\mapsto kN+a$. Flattening
$\Mat b{\Mat N\C}\to\Mat{bN}\C$ is an algebra isomorphism, and a block matrix with blocks of rank at
most $u$ has rank at most $b^2u$, as a sum of $b^2$ single-block matrices. Let $M\ge bN$, $r\in\N$, $\gamma_0,\gamma_1,\gamma_2\in\C$ and $T',X',Y'\in\Mat M\C$
with $\comm{T'}{X'}=\comm{T'}{Y'}=0$,
\[
\rk\bigl(\pad_M(\diag A+\gamma_0)^{[b]}-T'\bigr),\ \rk\bigl(\pad_M(\gamma_1+\Lx)^{[b]}-X'\bigr),\
\rk\bigl(\pad_M(\gamma_2+\Ly)^{[b]}-Y'\bigr)\le r.
\]
Then $sm/4-bm/2\le5r\Gam$, with $\Gam$ as in the proof of \cref{thm:rational}. For the proof let
$f_\gamma(z)=(z-\gamma)+(\gamma^{-1})^4(\gamma-z)^5\in\C[z]$ with $0^{-1}=0$. It has degree at most
$5$, it is divisible by $z$, and $f_\gamma(\gamma+L)=L$ whenever $L^5=0$. Let $j\colon\Gr V^{\Fin b}\to\C^M$
be the flattening followed by the zero extension and $\pi$ the restriction followed by the inverse
flattening, so $\pi j=1$ and $\pad_MY^{[b]}=j\rep Yb\pi$. By \cref{def:pad}(iv),
$f_{\gamma_1}(\pad_M(\gamma_1+\Lx)^{[b]})=j\rep\Lx b\pi$, and likewise for $\Ly$, since
$\Lx^5=\Ly^5=0$ (\cref{prop:encoding}). The matrices $f_{\gamma_1}(X')$ and $f_{\gamma_2}(Y')$ commute
with $T'$ and, by \cref{lem:comparison}(a), lie within rank $5r$ of $j\rep\Lx b\pi$ and $j\rep\Ly b\pi$.
Each eigenspace of $A+\gamma_0$ lies in one block of $V$, of dimension $m$, and
\cref{lem:mixing} gives \eqref{eq:five-hyp} with $\gamma=6\cdot9\cdot39600^2$ and $c_1=0$.
Now \eqref{eq:encoding-direct} (proof of \cref{thm:rational}) with error $5r$ and $d_0=sm$ gives
the claim.

Conclusion. Take the model of Step 1 and $\gamma$ as in Step 2(ii). Let $K\in\N$ be a common bound
for chosen witnesses $C$ of Step 2(i) for the entries of all $P_j(\Lambda)$ and
$q_i(\Lambda)-t_iI_b$, which lie in $\mathcal I_D$ by Step 1 since $\phi(P_j)=0$, let $L\in\N$ be
one for chosen witnesses of \cref{lem:polynomial-errors}(b) for the $q_i$, and
$\varepsilon=1/(880b(L+1)\Gam)$. Given $\delta$, choose a prime $p\ge5$ so large that $s=p-1$
satisfies
\[
2bK<11\delta s,\qquad 8b\le s,\qquad 160b^2K\Gam\le s,
\]
let $m$, $N$ and $\tau$ be as above, $\Delta'=D(\tau)^{-1}$, and let $A_l\in\Mat{bN}\C$
be the flattening of the entrywise evaluation of $\Lambda_l$ at $(\Delta',\tau)$, with $\tau_i$
read in $\Mat N\C$. As flattening and evaluation are algebra maps, $x(A)$ is the flattening of
$x(\Lambda)$ evaluated at $(\Delta',\tau)$. By Step 2(i) each entry of $P_j(\Lambda)$
evaluates to rank at most $2Km$, so $\rk P_j(A)\le2b^2Km<\delta\cdot11bsm=\delta bN$, and $bN>0$.
Likewise $\rk\bigl(q_i(A)-\tau_i^{[b]}\bigr)\le2b^2Km$.

Let $B\in\Mat{n'}\C^g$ with $P_j(B)=0$ for all $j$ and suppose that $\rho$, the largest of $0$ and
the $\pd{A_l}{B_l}$, satisfies $\rho<\varepsilon bN$. As in (1), the $C_i=q_i(B)$ commute.
With $M=\max(bN,n')$, the identity of the proof of (1), with $a_i$ and
$(\Theta(q_i)-x_i)(a)$ replaced by $\tau_i^{[b]}$ and $q_i(A)-\tau_i^{[b]}$, gives
$\rk(\pad_M\tau_i^{[b]}-\pad_MC_i)\le r=2b^2Km+L\rho$.
Step 3 for $T'=\pad_MC_0$, $X'=\pad_MC_1$, $Y'=\pad_MC_2$
gives $sm/4-bm/2\le5\Gam(2b^2Km+L\rho)$. By the choice of $p$, $bm/2\le sm/16$ and
$10b^2Km\Gam\le sm/16$, and $5L\rho\Gam\le5(L+1)\rho\Gam<5(L+1)\varepsilon bN\Gam=sm/16$. Hence $sm/4<3sm/16$, a
contradiction.
\end{proof}

\section{Graph height and simultaneous monomial repair}\label{sec:repair}


This section concerns tuples of matrices whose minors carry little information, measured by their
number or by a height. \Cref{thm:monomial} repairs almost commuting tuples in which every matrix is
close to a monomial matrix, or has nearly full rank and few nonzero minors, by commuting invertible
monomial matrices of the same size; its proof repairs first the permutations and then the weights.
The same argument gives \cref{thm:height}(1): over small number fields, almost commuting invertible
matrices of size $K$ with heights at most $(\frac12\log2+\delta)K$ have such a repair within rank
$\varepsilon K$ when $\delta$ is small in terms of $\varepsilon$ and the length of the tuple. By
\cref{thm:height}(2), for length at least three every fixed positive excess above $\frac12\log2$
admits arbitrarily large totally unimodular integral examples with commutator ranks at most
$\delta K$ for any given $\delta>0$, built from the triples of
\cref{sec:integer}, that are separated by a positive fraction of their size from all commuting tuples
of any size over fields of characteristic zero.

\begin{definition}\label{def:minors}
Let $n\in\N$. For a commutative ring $R$, $A\in\Mat nR$ and $I,J\subseteq\Fin n$, $\mnr AIJ$ is the
determinant of the submatrix of $A$ with rows $I$ and columns $J$, both in increasing order, if
$\card I=\card J$, and $0$ otherwise; thus $\mnr A\emptyset\emptyset=1$. For a field $F$ and
$A\in\Mat nF$, $\mc(A)$ is the number of pairs $(I,J)$ with $\mnr AIJ\ne0$. A matrix over a ring is
monomial if each of its rows and each of its columns has exactly one nonzero entry. For a number
field $F$ and $A\in\Mat nF$,
\[
\hgt A=\frac1{[F:\Q]}\Bigl(\frac12\sum_\sigma\log\operatorname{Re}\det\bigl(I+\sigma(A)^*\sigma(A)\bigr)
+\sum_v\log\max_{I,J}v\bigl(\mnr AIJ\bigr)\Bigr),
\]
where $\sigma$ runs over all ring maps $F\to\C$, applied entrywise, so that complex conjugate
embeddings are counted separately, ${}^*$ is the conjugate transpose, and $v$ runs over the finite
places of $F$, indexed by the nonzero prime ideals $\mathfrak p$ of $\mathcal O_F$ with
$v(x)=(\mathrm N\mathfrak p)^{-\operatorname{ord}_{\mathfrak p}(x)}$ for $x\ne0$ and $v(0)=0$; only
finitely many terms of the second sum are nonzero.
\end{definition}

Below, integral matrices are read over a field $F$ through $\Z\to F$, and their ranks are taken
over $\Z$.

\begin{theorem}\label{thm:monomial}
For every $r\ge1$ and every real $\varepsilon>0$ there is a real $\delta>0$ such that for every small
field $F$, every $n\in\N$ and all $C_0,\dots,C_{r-1}\in\Mat nF$ with $\rk\comm{C_i}{C_j}\le\delta n$
for all $i,j$ and such that for every $i$
\[
\rk(C_i-M)\le\delta n\ \text{for some monomial }M\in\Mat nF,\quad\text{or}\quad
\rk C_i\ge(1-\delta)n\ \text{and}\ \log_2\mc(C_i)\le\rk C_i+\delta n,
\]
there are pairwise commuting monomial $B_0,\dots,B_{r-1}\in\GL nF$ with
$\rk(C_i-B_i)\le\varepsilon n$ for every $i$.
\end{theorem}

\begin{theorem}\label{thm:height}
\begin{enumerate}[label=(\arabic*)]
\item For every $r\ge1$ and every real $\varepsilon>0$ there is a real $\delta>0$ such that for every
small number field $F$, every $K\in\N$ and all $C_0,\dots,C_{r-1}\in\GL KF$ with
$\rk\comm{C_i}{C_j}\le\delta K$ and $\hgt{C_i}\le(\frac12\log2+\delta)K$ for all $i,j$, there are
pairwise commuting monomial $C'_0,\dots,C'_{r-1}\in\GL KF$ with $\rk(C_i-C'_i)\le\varepsilon K$
for every $i$.
\item For every $r\ge3$, all real $\tau>0$ and $\delta>0$ and every $L\in\N$ there are $K>L$ and
totally unimodular $C_0,\dots,C_{r-1}\in\GL K\Z$ with $\rk\comm{C_i}{C_j}\le\delta K$ and
$\hgt{C_i}\le(\frac12\log2+\tau)K$ for all $i,j$, where $C_i$ is read over $\Q$ in the height, such
that for every field $F$ of characteristic zero, every $N'\in\N$ and all pairwise commuting
$C'_0,\dots,C'_{r-1}\in\Mat{N'}F$ there is $i$ with
\[
\pd{C_i}{C'_i}\ge\min\Bigl(1,\frac{2\tau}{\log(3/2)}\Bigr)\frac K\cH .
\]
\end{enumerate}
\end{theorem}

\subsection{Weights on commuting permutations}\label{sec:repair-weights}

Every monomial $B\in\Mat nF$ has the form $Be_x=w(x)e_{\sigma x}$ for a permutation $\sigma$ of
$\Fin n$ and $w\colon\Fin n\to F^\times$. Following the column $x$ around a square, $B_iB_je_x=
w_j(x)w_i(\sigma_jx)e_{\sigma_i\sigma_jx}$, so two such matrices commute exactly when their
permutations commute and their weights satisfy the identity \eqref{eq:cocycle} below at every point.
Almost commuting permutations are close to commuting ones in normalised Hamming distance by
\cite[Corollary~6.5]{AP15}, with a polynomial rate by \cite[Theorem~1.16]{BM18}; we repair the
permutations with the exponent $1/r$ of \cite[Theorem~1.2(a)]{LiPerm}, R0094 of
\cite{clarelab2026math}.

\begin{proposition}\label{prop:cocycle}
For every $r\ge1$ and every real $\varepsilon>0$ there is a real $\beta_*>0$ with the following
property. Let $X$ be a small finite set, $A$ a small abelian group, written multiplicatively,
$t_0,\dots,t_{r-1}$ pairwise commuting permutations of $X$ and $w_0,\dots,w_{r-1}\colon X\to A$, and
let $Z$ be the set of $x\in X$ for which
\begin{equation}\label{eq:cocycle}
w_i(x)\,w_j(t_ix)=w_j(x)\,w_i(t_jx)
\end{equation}
fails for some $i,j$. If $\card Z\le\beta_*\card X$, there are pairwise commuting permutations
$s_0,\dots,s_{r-1}$ of $X$ and $v_0,\dots,v_{r-1}\colon X\to A$ with
$v_i(x)v_j(s_ix)=v_j(x)v_i(s_jx)$ for all $i,j,x$ and
$\card{\{x:(s_ix,v_i(x))\ne(t_ix,w_i(x))\}}\le\varepsilon\card X$ for every $i$.
\end{proposition}

\begin{proof}
Choose $N\in\N$ with $N>1/\varepsilon$ and let $R_*$ be the bound for $d_*+\rho$ of \cref{prop:tiles}
for $r$ and $N$. For $z\in\Z^r$ write $t^z=\prod_it_i^{z_i}$, a
well defined action of $\Z^r$. In every orbit choose a base point $o$; its stabiliser $\Lambda_o$
contains a positive multiple of every unit vector, and \cref{prop:tiles} with $\theta=1/(72rN)$ and
$\eta=1/(3N)$ gives for $\Lambda_o$ the short periods $b_k$, the vectors $c_l$, the finite set $D_*$,
the decomposition $z=\red z+\sum_kn_k(z)b_k+\sum_lm_l(z)c_l$, the forms $\varphi_j$ ($j<p\le r$) and
the bounds $d_*,\beta,B,\rho$. By uniqueness of
the decomposition, adding $\sum_kn_kb_k+\sum_lm_lc_l$ to $z$ leaves $\red z$ unchanged and adds $n_k$,
$m_l$ to the coefficients, and $\red(\red z+u)=\red(z+u)$. Call $d\in D_*$ inner for $i$ if $m(d+e_i)=0$ and $\abs{n_k(d+e_i)}\le B$ for every $k$; by \cref{prop:tiles}(c) at most $\eta\card{D_*}$ points of $D_*$ are not inner for $i$.

Step 1 (tiles). Let $x=t^{z_0}o$. By surjectivity there is $\lambda\in\Lambda_o$ with
$\varphi_j(\lambda)=\fl{\varphi_j(z_0)}$, so $z=z_0-\lambda$ is a lift of $x$ with all
$\varphi_j(z)\in[0,1)$. Two such lifts differ by $\lambda\in\Lambda_o$ with integral
$\varphi_j(\lambda)$ of absolute value less than $1$, hence zero, hence $\lambda=\sum_kn_kb_k$.
Therefore $\red x=\red z$ and the corner $c(x)=\sum_lm_l(z)c_l$ are well defined, and
$x=t^{c(x)+\red x}o$. Call $x$ kept if $\varphi_j(c(x)+d)\in[0,1)$ for all $j$ and $d\in D_*$, good if
$t^{c(x)+u}o\notin Z$ whenever $\abs u\le\rho$, and regular if it is both. If $x$ is regular and
$d\in D_*$, then $y=t^{c(x)+d}o$ has the lift $c(x)+d$, so $\red y=d$, $c(y)=c(x)$ and $y$ is regular.
Hence the regular points form full tiles $\{t^{c+d}o:d\in D_*\}$, and $d\mapsto t^{c+d}o$ is a
bijection from $D_*$ onto the tile: if $t^{c+d}o=t^{c+d'}o$, then $c+d$ and $c+d'$ are two lifts of
the same point with all $\varphi_j$ in $[0,1)$, so they have the same reduction, and $d=d'$.

Since $\varphi_j$ vanishes on the $b_k$, $\varphi_j(c(x)+d)=\varphi_j(z)+\varphi_j(d-\red z)$ with
$\abs{\varphi_j(d-\red z)}\le\theta$, so a point that is not kept has some $\varphi_j(z)$ within
$\theta$ of an integer. For each $j$ some $a=\varphi_j(e_i)$ is nonzero, as $\varphi$ is onto, and
$\abs a\le\theta\le1/8$. A lift of $t_ix$ differs from $z+e_i$ by an element of $\Lambda_o$, so
$t_i$ advances $\varphi_j$ of the lift by $a$ modulo one, and \cref{lem:boundary} on the orbit $O$
bounds these points by $3\theta\card O\le24\theta\card O$. Summing over $j$, at most $24r\theta\card O$ points of
$O$ are not kept. A point $x$ that is not good equals $t^{\red x-u}y$ with $y\in Z$ and
$\abs{\red x-u}\le d_*+\rho\le R_*$; all of them lie in $\bigcup_{\abs v\le R_*}t^v(Z)$, of size at
most $(2R_*+1)^r\card Z$.

Step 2 (potential). Fix a regular point with corner $c$ and put $\omega(u,i)=w_i(t^{c+u}o)$. No
$t^{c+u}o$ with $\abs u\le\rho$ lies in $Z$, so $\omega(u,i)\omega(u+e_i,j)=
\omega(u,j)\omega(u+e_j,i)$ on the box $Q=\{\abs u\le\rho\}$. There is $f\colon\Z^r\to A$ with
$f(0)=1$ and $f(u+e_i)=f(u)\omega(u,i)$ whenever $u,u+e_i\in Q$: one adds the coordinates one at a
time, passing from $g$ to $u\mapsto g(u')\prod_{0\le\ell<u_j+\rho}\omega(u'+\ell e_j,j)$, where
$u'$ agrees with $u$ except that $u'_j=-\rho$; the square identity shows that steps in the earlier
coordinates are preserved. Finally one divides by the value at $0$ and extends $f$ arbitrarily from
$Q$ to $\Z^r$. For $l\in\Lambda_o$ the
labels are $l$-periodic, so $f(u+l)/f(u)$ is unchanged along unit steps in the box of all $u$ with
$u,u+l\in Q$ and is constant there; hence $f(u+l)=f(u)f(l)$ when $u,l,u+l\in Q$. Induction on
$\abs n$, with $f(-l)=f(l)^{-1}$, gives $f(u+nl)=f(u)f(l)^n$ when $\abs l\le\beta$ and
$\abs u+\abs n\beta\le\rho$. We claim the period identity
\[
f\Bigl(u+\sum_kn_kb_k\Bigr)=f(u)\prod_kf(b_k)^{n_k}\qquad(\abs u\le d_*+1,\ \abs{n_k}\le B).
\]
If $qB=0$, every such coefficient vector $n$ is zero and the period identity is immediate.
Otherwise $\beta\le\rho$ by $d_*+1+qB\beta\le\rho$, so every $b_k$ lies in $Q$, and adding the
periods one at a time, each partial sum $u'$ satisfies $\abs{u'}+\abs{n_k}\beta\le d_*+1+qB\beta\le\rho$,
which gives the period identity.
Put $\Phi(z)=f(\red z)\prod_kf(b_k)^{n_k(z)}$ on $\Z^r$. Then $\Phi(z+\sum_kn_kb_k+\sum_lm_lc_l)=
\Phi(z)\prod_kf(b_k)^{n_k}$, hence $\Phi(\red z+u)/\Phi(\red z)=\Phi(z+u)/\Phi(z)$ for all $u$.

Step 3 (repair and counting). For a regular $x$ with $d=\red x$, $c=c(x)$ and $\Phi$ built at $c$ put
$s_ix=t^{c+\red(d+e_i)}o$ and $v_i(x)=\Phi(d+e_i)/\Phi(d)$; elsewhere $s_ix=x$ and $v_i(x)=1$. Then
$s_ix$ is regular in the same tile with $\red(s_ix)=\red(d+e_i)$, so $s_i$ preserves orbits and
tiles. Translation followed by reduction, $d\mapsto\red(d+e_i)$, is invertible on $D_*$, with inverse
$d\mapsto\red(d-e_i)$, since $\red(\red(d+e_i)-e_i)=\red d=d$ and likewise in the other order;
hence $s_i$ permutes every tile, and it is a permutation of $X$. As $\red(\red(d+e_j)+e_i)=\red(d+e_i+e_j)$
the $s_i$ commute, and the identity for $\Phi$ telescopes:
$v_i(x)v_j(s_ix)=\Phi(d+e_i+e_j)/\Phi(d)=v_j(x)v_i(s_jx)$. If $x$ is regular and $d$ is inner for
$i$, then $d+e_i=\red(d+e_i)+\sum_kn_k(d+e_i)b_k$ with $\sum_kn_kb_k\in\Lambda_o$, so $s_ix=t^{c+d+e_i}o
=t_ix$, and the period identity with $u=\red(d+e_i)$, $\abs u\le d_*$, gives
$v_i(x)=f(d+e_i)/f(d)=\omega(d,i)=w_i(x)$. In every full tile of regular points at most $\eta\card{D_*}$
points $t^{c+d}o$ have $d$ not inner for $i$. Hence, for every $i$,
\[
\card{\{x:(s_ix,v_i(x))\ne(t_ix,w_i(x))\}}\le(24r\theta+\eta)\card X+(2R_*+1)^r\card Z
=\frac2{3N}\card X+(2R_*+1)^r\card Z.
\]
Put $\beta_*=1/(3N(2R_*+1)^r)$; if $\card Z\le\beta_*\card X$, the right side is at most $\card X/N\le\varepsilon\card X$.
\end{proof}

\subsection{Near monomial tuples}\label{sec:repair-monomial}

For a permutation $\sigma$ of $\Fin n$ and $w\colon\Fin n\to F^\times$ let $W(\sigma,w)\in\Mat nF$
be given by $W(\sigma,w)e_x=w(x)e_{\sigma x}$. For permutations $s_0,\dots,s_{r-1}$ of a finite set,
$\operatorname{def}(s)$ is the number of triples $(x,i,j)$ with $i<j$ and $s_is_jx\ne s_js_ix$.

\begin{proposition}\label{prop:near-monomial}
For every $r\ge1$ and every real $\varepsilon>0$ there is a real $e>0$ such that for every small
field $F$, every $n\in\N$ and all $C_0,\dots,C_{r-1}\in\Mat nF$ with $\rk\comm{C_i}{C_j}\le en$ for
all $i,j$ and with a monomial $M_i\in\Mat nF$ satisfying $\rk(C_i-M_i)\le en$ for every $i$, there
are pairwise commuting monomial $B_0,\dots,B_{r-1}\in\GL nF$ with $\rk(C_i-B_i)\le\varepsilon n$ for
every $i$.
\end{proposition}

\begin{proof}
Four facts come first. (a) Every monomial matrix is some $W(\sigma,w)$, and $W(\sigma,w)$ is a
unit. (b) $W(\sigma,w)W(\tau,v)=W(\sigma\tau,x\mapsto v(x)w(\tau x))$. (c) The number $D$ of $x$
with $(\sigma x,w(x))\ne(\tau x,v(x))$ satisfies $\rk(W(\sigma,w)-W(\tau,v))\le D\le
2\rk(W(\sigma,w)-W(\tau,v))$, since the nonzero columns of the difference are those at the $D$
points, and every column vanishing on $\rk(W(\sigma,w)-W(\tau,v))$ rows that span the row space,
each with at most two nonzero entries, vanishes. (d) If $\kappa\ge0$ and $\rk\comm{W(s_i,w_i)}{W(s_j,w_j)}\le\kappa n$ for all $i,j$,
then (b), (c) and a sum over pairs bound $\operatorname{def}(s)$ and the number of points failing
\eqref{eq:cocycle} for $(s,w)$ by $2r^2\kappa n$.

The constants depend only on $r$ and $\varepsilon$. Let $\beta_*$ be given by \cref{prop:cocycle}
for $r$ and $\varepsilon/3$, and $a=\min(\varepsilon/3,\beta_*/(10r^2))$. For $r=1$ put $d=1$. For
$r\ge2$, R0094 of \cite{clarelab2026math} gives a natural number $C=C(r)$ such that for every $n$
and all permutations $s_0,\dots,s_{r-1}$ of $\Fin n$ there are pairwise commuting permutations
$t_0,\dots,t_{r-1}$ for which the number $c$ of pairs $(i,x)$ with $s_ix\ne t_ix$ satisfies
$c^r\le Cn^{r-1}\operatorname{def}(s)$; put $d=a^r/(2r^2(C+1))$. Let $e=\min(a,d)/5$. Thus if
$\operatorname{def}(s)\le2r^2dn$, there are commuting $t_i$ (for $r=1$, $t=s$) with $c\le an$, as
$c^r\le Ca^rn^r/(C+1)$.

By (a) write $M_i=W(s_i,w_i)$. Changing one factor at a time (\cref{def:pad}(iii) and
\cref{lem:comparison}(a)) gives $\rk\comm{M_i}{M_j}\le5en$, so by (d)
$\operatorname{def}(s)\le10r^2en\le2r^2dn$ and we obtain such $t_i$. By (c), $P_i=W(t_i,w_i)$ has
$\rk(M_i-P_i)\le an$, so $\rk\comm{P_i}{P_j}\le5en+4an\le5an$ and by (d) at most
$10r^2an\le\beta_*n$ points fail \eqref{eq:cocycle} for $(t,w)$. \Cref{prop:cocycle} with $X=\Fin n$
and $A=F^\times$ gives commuting $u_i$ and $v_i$ satisfying \eqref{eq:cocycle} with at most
$\varepsilon n/3$ changed pairs for each $i$; by (a) and (b) the $B_i=W(u_i,v_i)$ are commuting
monomial units, and by (c) $\rk(C_i-B_i)\le(e+a+\varepsilon/3)n\le\varepsilon n$.
\end{proof}

\begin{proof}[Proof of \cref{thm:monomial} and of \cref{thm:height}(1)]
Let $e$ be given by \cref{prop:near-monomial} for $r$ and $\varepsilon$. For \cref{thm:monomial}
take $\delta=e/1562$. In the second alternative, R0077 of \cite{clarelab2026math}
(\cite[Theorem~1.2]{LiRigidity}) gives a monomial $M$ with $\rk(C_i-M)\le1560(\log_2\mc(C_i)-\rk
C_i)+2(n-\rk C_i)\le1562\delta n=en$; the first alternative and the commutators are within $\delta
n\le en$. For \cref{thm:height}(1) take $\delta=\min(e,e\log2/3120)$. For $C\in\GL KF$, R0078
(\cite[Theorem~1.3]{LiRigidity}) gives a monomial $M$ with
$\rk(C-M)\le1560(2\hgt C/\log2-K)\le3120\delta K/\log2\le eK$. In both cases
\cref{prop:near-monomial} completes the proof.
\end{proof}

\subsection{Integral examples above the threshold}

\begin{proof}[Proof of \cref{thm:height}(2)]
First two facts on heights. (i) If $A\in\Mat K\Z$ is totally unimodular, read over $\Q$,
then $\hgt A=\frac12\log\mc(A)$: all minors lie in $\{0,1,-1\}$, so by the empty minor every finite
maximum is $1$, and $\operatorname{Re}\det(I+A^*A)=\sum_{I,J}\abs{\mnr AIJ}^2=\mc(A)$. (ii) If
$A\in\Mat K\Q$ and all nonzero entries in the rows and columns with index in $P\subseteq\Fin K$ are
diagonal, then $\mc(A)\le2^{2(K-\card P)+\card P}$, since $\mnr AIJ\ne0$ forces $I\cap P=J\cap P$
(otherwise a row or a column of the submatrix vanishes).

Let $\tau,\delta>0$ and $L$ be given. Put $c=\ceilN{1/\delta}$, $h=c+4$ and $s=2h$, so that $s\ge8$
and $s\delta\ge2$. Choose a prime $p\ge32400s+L$ and put
\[
\bar m=p^2+p+1,\quad q=\ceilN{1/\tau},\quad K_0=11s\bar m,\quad e=qK_0,\quad
K=K_0+e=11s\bar m(1+q),
\]
so that $\bar m\ge32400s$ and $\bar m>L$. Let
$T,X,Y\in\Mat K\Z$ be the triple of \cref{prop:integral-shifts} with these $h$, $s$, $p$ and $e$
appended coordinates, enumerated by $\Fin K$. Here $T=P_\sigma$ is a permutation matrix and, by that
proposition, $(X-I)^5=(Y-I)^5=0$, so the three matrices lie in $\GL K\Z$; they are totally
unimodular, $\comm XY=\comm TY=0$ and $\rk\comm TX\le2\bar m\le11\bar ms\delta\le\delta K$, and
$\comm XT=-\comm TX$. Moreover $L<\bar m\le K$.

As $\sigma$ fixes $\Fin e$ and $f_x,f_y$ are undefined on $\Fin e$ and take no values there, on the
appended coordinates all three matrices are the identity, and their rows and columns there have no
other nonzero entry. By (i) and (ii) with $\card P=e$, each $A\in\{T,X,Y\}$ satisfies
\[
\hgt A\le(2K_0+e)\frac{\log2}2=\frac{\log2}2K+\frac{\log2}2K_0\le\Bigl(\frac12\log2+\tau\Bigr)K,
\]
because $\log2\le1$ and $\tau q\ge1$ give $K_0\frac{\log2}2\le\tau qK_0\le\tau K$.

Separation over $\C$. Put $c_\tau=\min(1,2\tau/\log(3/2))$. Let $T',X',Y'\in\Mat{N'}\C$ commute
pairwise and suppose that the three distances from $T,X,Y$ are all less than $c_\tau K/\cH$. With
$M=\max(K,N')$ let $k$ be the largest of $\rk(\pad_MT-\pad_MT')$, $\rk(\pad_MX-\pad_MX')$ and
$\rk(\pad_MY-\pad_MY')$. The padded matrices still commute by \cref{def:pad}(i), and $2s\le\bar m$,
so \cref{prop:padded-integral} gives
\[
\frac{s\bar m}4-\frac{\bar m}2-2025s^2\le6\GamI k.
\]
As $s\ge8$ we have $\bar m/2\le s\bar m/16$, and as $\bar m\ge32400s$ we have $2025s^2\le s\bar m/16$;
hence $s\bar m/8\le6\GamI k$. Next, $c_\tau(1+q)\le14/(5\log(3/2))$: if $q\le5$ this follows from
$c_\tau\le1$ and $\log(3/2)\le7/15$; if $q\ge6$, then $(q-1)\tau<1$ gives $\tau(1+q)<(q+1)/(q-1)\le7/5$,
and $c_\tau\le2\tau/\log(3/2)$. Therefore
\[
\frac{s\bar m}8\le6\GamI k<6\GamI\cdot\frac{11c_\tau(1+q)}{\cH}\,s\bar m
\le\frac{66\cdot14\,\GamI}{5\log(3/2)\,\cH}\,s\bar m\le\frac{s\bar m}8,
\]
using $\log(3/2)\ge0.4037$ and $\GamI=36\,582\,036\,480\,054.5$, a contradiction.

Finally let $r\ge3$ and put $C_i=T,X,Y$ according as $i\equiv0,1,2\pmod3$; all requirements on the
$C_i$ hold by the above. Let $F$ have characteristic zero and let $C'_0,\dots,C'_{r-1}\in\Mat{N'}F$
commute pairwise. With $M=\max(K,N')$ the matrices $\pad_MC'_0,\pad_MC'_1,\pad_MC'_2$ commute, and
\cref{lem:specialisation}, applied to the rational matrices $\pad_MT,\pad_MX,\pad_MY$ and these,
gives pairwise commuting $T'',X'',Y''\in\Mat M\C$ with $\rk(\pad_MT-T'')\le\rk(\pad_MT-\pad_MC'_0)$
and the same for $X$ and $Y$, the left sides over $\C$ and the right sides over $F$. By the case of
$\C$ and \cref{def:pad}(i), (ii), some $i\in\{0,1,2\}$ has $c_\tau K/\cH\le\pd{C_i}{C'_i}$.
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  shorthand = {CLM},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0174 at commit 16a0d6d0 and batch B0038 at commit 07654e6e},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@incollection{Arzhantseva24,
  author = {Arzhantseva, Goulnara},
  title = {{Questions by G. Arzhantseva}},
  date = {2024},
  booktitle = {Mini-Workshop: Growth and Expansion in Groups},
  series = {Oberwolfach Reports},
  number = {17/2024},
  pages = {1034--1035},
  publisher = {EMS Press},
  note = {Contributions to the open problem session},
  doi = {10.4171/OWR/2024/17},
}

@online{Ganz26,
  author = {Ganz, David},
  title = {{Almost Commuting Matrices in the Rank Metric: Finite repairs over arbitrary fields and the dimensions of plane representations}},
  date = {2026-12},
  note = {Hexagon 2612.06947v1},
  url = {https://hexagonmath.org/pdf/2612.06947v1}
}

@online{EG21,
  author = {Elek, Gábor and Grabowski, Łukasz},
  title = {{Almost commuting matrices with respect to the rank metric}},
  date = {2021-04-01},
  eprinttype = {arxiv},
  eprint = {1708.05338v3},
}

@online{BachnerLie,
  author = {Bachner, Benjamin},
  title = {{Uniform rank-metric stability of Lie algebras and groups}},
  date = {2026-04-15},
  eprinttype = {arxiv},
  eprint = {2408.15614v2},
}

@online{BBG25,
  author = {Bauer, Tomer and Blachar, Guy and Greenfeld, Be’eri},
  title = {{Rank-stability of polynomial equations}},
  date = {2025-07-10},
  eprinttype = {arxiv},
  eprint = {2401.04676v2},
}

@online{AP15,
  author = {Arzhantseva, Goulnara and Păunescu, Liviu},
  title = {{Almost commuting permutations are near commuting permutations}},
  date = {2015-03-22},
  eprinttype = {arxiv},
  eprint = {1410.2626v2},
}

@online{BM18,
  author = {Becker, Oren and Mosheiff, Jonathan},
  title = {{Abelian groups are polynomially stable}},
  date = {2018-11-01},
  eprinttype = {arxiv},
  eprint = {1811.00578v1},
}

@online{GR08,
  author = {Glebsky, Lev and Rivera, Luis Manuel},
  title = {{On low rank perturbations of complex matrices and some discrete metric spaces}},
  date = {2008-09-02},
  eprinttype = {arxiv},
  eprint = {0802.3874v2},
}

@online{LZ08,
  author = {Lubotzky, Alexander and Zelmanov, Efim},
  title = {{Dimension expanders}},
  date = {2008-04-15},
  eprinttype = {arxiv},
  eprint = {0804.0481v2},
}

@online{LiPairs,
  author = {Li, Yifeng},
  title = {{Almost commuting pairs of matrices are close in rank to commuting pairs}},
  date = {2026-12-24},
  note = {Zenodo, v3, 64 pp.},
  doi = {10.5281/zenodo.25607249},
}

@online{LiPerm,
  author = {Li, Yifeng},
  title = {{Almost commuting permutations are close to commuting permutations with the optimal exponent}},
  date = {2026-12},
  note = {Hexagon 2612.10323v1, 75 pp.},
  url = {https://hexagonmath.org/pdf/2612.10323v1}
}

@online{LiRigidity,
  author = {Li, Yifeng},
  title = {{Rigidity of coordinate systems with few bases or small information defect}},
  date = {2026-12-29},
  note = {Zenodo, record 25735866, 45 pp.},
  doi = {10.5281/zenodo.25735866},
}

@article{Davidson85,
  author = {Davidson, Kenneth R.},
  title = {{Almost commuting Hermitian matrices}},
  date = {1985},
  journaltitle = {Mathematica Scandinavica},
  volume = {56},
  pages = {222--240},
  url = {https://journals.msp.org/mscand/article/download/1530/1529}
}

@software{clareB0112,
  author = {{clareLab}},
  title = {math, batch B0112},
  date = {2026},
  version = {fa01a238},
  shorthand = {B0112},
  url = {https://github.com/clareLab/math/tree/B0112/batches/B0112}
}

@software{clareB0163,
  author = {{clareLab}},
  title = {math, batch B0163},
  date = {2026},
  version = {d54d06dd},
  shorthand = {B0163},
  url = {https://github.com/clareLab/math/tree/B0163/batches/B0163}
}

@software{clareB0139,
  author = {{clareLab}},
  title = {math, batch B0139},
  date = {2026},
  version = {ef7e649d},
  shorthand = {B0139},
  url = {https://github.com/clareLab/math/tree/B0139/batches/B0139}
}

@online{LiUniform,
  author = {Li, Yifeng},
  title = {{Uniform rank stability and virtually abelian groups}},
  date = {2026-12-29},
  note = {Zenodo, v1, 23 pp.},
  doi = {10.5281/zenodo.25738528}
}

@article{GP69,
  author = {Gel'fand, I. M. and Ponomarev, V. A.},
  title = {{Remarks on the classification of a pair of commuting linear transformations in a finite-dimensional space}},
  journaltitle = {Funktsional'nyi Analiz i ego Prilozheniya},
  volume = {3},
  number = {4},
  date = {1969},
  pages = {81--82},
  note = {English translation: Functional Analysis and Its Applications 3 (1969), no.~4, 325--326, DOI: \href{https://doi.org/10.1007/BF01076321}{10.1007/BF01076321}}
}

@article{Burger91,
  author = {Burger, Marc},
  title = {{Kazhdan constants for $SL(3,\mathbb Z)$}},
  journaltitle = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume = {413},
  date = {1991},
  pages = {36--67},
  doi = {10.1515/crll.1991.413.36}
}

@online{Kassabov,
  author = {Kassabov, Martin},
  title = {{Kazhdan constants for $SL_n(\mathbb Z)$}},
  date = {2003-11-26},
  eprinttype = {arxiv},
  eprint = {math/0311487v1}
}

\appendix
\crefalias{section}{appendix}

\section{Uniform tiles for finite orbits}\label{app:lattice}


This appendix proves \cref{prop:tiles}, which the proof of \cref{prop:cocycle} applies to a
stabiliser $\Lambda\le\Z^r$. Throughout, $e_i$ are the coordinate vectors of $\Z^r$ and $\R^r$,
$\abs z=\max_i\abs{z_i}$ on $\Z^r$, and $\nrm x$ is the norm of a real inner product space. A unit
step $d\mapsto d+e_i$ from a tile point $d\in D_*$, reduced back to $D_*$, moves the coefficients of
the short periods $b_k\in\Lambda$ by at most $B$, which the period factors of the potential absorb;
it moves a coefficient of a long vector $c_l$ only when a coordinate of $d$ is near an integer,
which by \cref{lem:boundary} is rare.

\begin{lemma}\label{lem:boundary}
Let $S$ be a finite subset of a set $\alpha$, let $g\colon\alpha\to\alpha$ map $S$ into $S$ and
be injective on $S$, and let $v\colon\alpha\to\R$ and $a,\theta\in\R$ satisfy $a\ne0$,
$\abs a\le\theta$ and, for every $y\in S$, $v(gy)=v(y)+a+n$ for some $n\in\Z$. Then at most
$3\theta\card S$ points $y\in S$ satisfy $\abs{v(y)-n}\le\theta$ for some $n\in\Z$, and at most
$(2\theta+a)\card S$ of them if $a>0$.
\end{lemma}

\begin{proof}
Replacing $v,a$ by $-v,-a$ leaves the hypotheses and the counted set unchanged, and
$2\theta+\abs a\le3\theta$, so it suffices to prove the second bound; let $a>0$ and let $T$ be the
counted set. First, if $c\in\R$, $M\in\N$ and $J$ is a set of $j<M$ such that $c+ja$ lies within
$\theta$ of an integer, then $\card J\le(Ma+2\theta+1)(2\theta/a+1)$: the integers that occur lie
in $[c-\theta,c+Ma+\theta]$, so there are at most $Ma+2\theta+1$ of them, and each is within
$\theta$ of $c+ja$ for at most $2\theta/a+1$ values of $j$. By induction $v(g^jy)=v(y)+ja+n_j$ with
$n_j\in\Z$, and $g^j$ is a bijection of $S$, so exactly $\card T$ points $y\in S$ have $g^jy\in T$.
Counting the pairs $(y,j)$ with $j<M$ and $g^jy\in T$ in both orders, with $c=v(y)$ for fixed $y$,
gives $M\card T\le\card S(Ma+2\theta+1)(2\theta/a+1)$ for every $M\in\N$. Dividing by $M$ and
letting $M\to\infty$ gives $\card T\le a\card S(2\theta/a+1)=(2\theta+a)\card S$.
\end{proof}

For $R\in\N$ let $V(R)\le\R^r$ be the real span of $\{z\in\Lambda:\abs z\le R\}$.

\begin{proposition}\label{prop:tiles}
Let $r,N\ge1$ and let $\Lambda\le\Z^r$ be a subgroup containing a positive
integer multiple of every $e_i$. Put $\theta=1/(72rN)$, $\eta=1/(3N)$ and, for $R\in\N$,
\[
\begin{gathered}
B_0(R)=r!\,(rR)^r,\quad\ell(R)=72rN\,B_0(R),\quad\omega(R)=r\bigl(rR+\ell(R)\bigr),\quad
\Omega(R)=\omega(R)+1+r\bigl(B_0(R)+1\bigr)rR,\\
\sigma(R)=r^2R+72rN\cdot2^r\,r!\,r\,\bigl(2\omega(R)+1\bigr)+1,\qquad s_k=\sigma^k(1),\qquad
R_*=\omega(s_{r+1})+\Omega(s_{r+1}).
\end{gathered}
\]
There are $q,a,p,d_*,\rho,B,\beta\in\N$ with $p\le r$, vectors $b_0,\dots,b_{q-1}\in\Lambda$ and
$c_0,\dots,c_{a-1}\in\Z^r$, a finite set $D_*\subset\Z^r$, maps $\red\colon\Z^r\to\Z^r$,
$n\colon\Z^r\to\Z^q$, $m\colon\Z^r\to\Z^a$ and additive maps
$\varphi_0,\dots,\varphi_{p-1}\colon\Z^r\to\R$ such that:
\begin{enumerate}[label=(\alph*)]
\item for every $z\in\Z^r$, $\red z\in D_*$ and $z=\red z+\sum_kn_k(z)b_k+\sum_lm_l(z)c_l$; if
$d,d'\in D_*$, $\nu,\nu'\in\Z^q$, $\mu,\mu'\in\Z^a$ and
$d+\sum_k\nu_kb_k+\sum_l\mu_lc_l=d'+\sum_k\nu'_kb_k+\sum_l\mu'_lc_l$, then $d=d'$, $\nu=\nu'$ and
$\mu=\mu'$;
\item $\abs{b_k}\le\beta$ for every $k$, $\abs d\le d_*$ for every $d\in D_*$,
$d_*+1+qB\beta\le\rho$ and $d_*+\rho\le R_*$;
\item for every $i$, at most $\eta\card{D_*}$ points $d\in D_*$ have $m(d+e_i)\ne0$ or
$\abs{n_k(d+e_i)}>B$ for some $k$;
\item $\varphi_j(l)\in\Z$ for $l\in\Lambda$; for every $\nu\in\Z^p$ some $l\in\Lambda$ has
$\varphi_j(l)=\nu_j$ for every $j$; every $l\in\Lambda$ with $\varphi_j(l)=0$ for every $j$ is an
integral combination of the $b_k$; $\varphi_j(b_k)=0$ for all $j,k$; and $\abs{\varphi_j(z)}\le\theta$
for every $j$ and every $z\in\Z^r$ with $\abs z\le2d_*+1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Step 1 (choice of scale). As $r\ge1$, $\sigma(R)\ge R$, so $k\mapsto s_k$ is increasing, $s_k\ge1$, and
the spaces $V(s_k)$ increase. If $V(s_{t+1})\ne V(s_t)$ for every $t\le r$, then
$\dim V(s_{r+1})\ge r+1$, which is impossible. Fix $t\le r$ with $V(s_{t+1})=V(s_t)$ and put
$R=s_t$, $R'=s_{t+1}=\sigma(R)$, $V=V(R)$; thus every $l\in\Lambda$ with $\abs l\le R'$ lies in
$V$. From the finite set $\{z\in\Lambda:\abs z\le R\}$ choose linearly independent
$v_0,\dots,v_{q-1}$ spanning $V$, and complete them by coordinate vectors
$e_{j_0},\dots,e_{j_{a-1}}$ to a basis of $\R^r$, so that $q+a=r$. Write $\kappa_k(y)$ and
$\kappa'_l(y)$ for the coordinates of $y\in\R^r$ in this basis at $v_k$ and at $e_{j_l}$.

Step 2 (short directions). We find $b_0,\dots,b_{q-1}\in\Lambda$ with $\abs{b_k}\le qR$,
$\kappa'(b_k)=0$, $\kappa_i(b_k)=0$ for $i>k$ and $\kappa_k(b_k)>0$ such that every $l\in\Lambda$
with $\kappa'(l)=0$, that is $l\in\Lambda\cap V$, is an integral combination of the $b_k$. For $k<q$ let $S_k$ be the finite set
of $z\in\Lambda$ with $\abs z\le qR$, $\kappa'(z)=0$, $\kappa_i(z)=0$ for $i>k$,
$0<\kappa_k(z)\le1$ and $0\le\kappa_i(z)<1$ for $i<k$. It contains $v_k$; let $b_k\in S_k$
minimise $\kappa_k$ and $\gamma_k=\kappa_k(b_k)$. Let $z\in\Lambda$ with $\kappa'(z)=0$ and
$\kappa_i(z)=0$ for $i>k$, and let $\mu=z-\fl{\kappa_k(z)/\gamma_k}b_k$, so that
$0\le\kappa_k(\mu)<\gamma_k$. If $\kappa_k(\mu)>0$, then
$\mu'=\mu-\sum_{i<k}\fl{\kappa_i(\mu)}v_i$ satisfies the vanishing conditions,
$0\le\kappa_i(\mu')<1$ for $i<k$ and $\kappa_k(\mu')=\kappa_k(\mu)\in(0,1]$; as
$\mu'=\sum_i\kappa_i(\mu')v_i$ with $\abs{\kappa_i(\mu')}\le1$ and $\abs{v_i}\le R$, also
$\abs{\mu'}\le qR$. Then $\mu'\in S_k$ and $\kappa_k(\mu')<\gamma_k$, a contradiction. Hence
$\kappa_k(z-\nu b_k)=0$ for some $\nu\in\Z$. Applying this for $k=q-1,\dots,0$ to
$l\in\Lambda\cap V$ leaves the zero vector. By triangularity, $b_0,\dots,b_{q-1},e_{j_0},\dots,e_{j_{a-1}}$ are linearly
independent, hence a basis of $\R^r$, and the $b_k$ span $V$, since they lie in $V$ and generate
every $v_k$.

Step 3 (coordinate bound). The integral matrix $Q$ with columns
$b_0,\dots,b_{q-1},e_{j_0},\dots,e_{j_{a-1}}$ has entries of absolute value at most $rR\ge1$, as
$\abs{b_k}\le qR\le rR$, and $\abs{\det Q}\ge1$. By expansion along row $i$, the $k$-th coordinate
of $e_i$ in this basis is $(Q^{-1})_{ki}=\det\bigl(Q[i\leftarrow e_k^\top]\bigr)/\det Q$, where row
$i$ of $Q$ is replaced by $e_k^\top$; as an $r\times r$ matrix with entries of absolute value at
most $x$ has determinant of absolute value at most $r!\,x^r$, these coordinates have absolute value
at most $B_0=B_0(R)$.

Step 4 (remaining directions). First let $E$ be a finite-dimensional real inner product space,
$W\le E$ a subspace of dimension $a'$, $L\le E$ an additive subgroup contained in $W$ and spanning
it, and $G>0$ with $\nrm x\ge G$ for every nonzero $x\in L$. We show by induction on $a'$ that there
are $\beta_0,\dots,\beta_{a'-1}\in L$ and linear forms $\psi_0,\dots,\psi_{a'-1}$ on $E$ with
$\psi_j(\beta_k)$ equal to $1$ if $j=k$ and to $0$ otherwise, $x=\sum_k\psi_k(x)\beta_k$ and $\psi_k(x)\in\Z$ for $x\in L$, and
$\abs{\psi_k(v)}\le2^{a'}a'!\,\nrm v/G$ for $v\in E$. For $a'=0$ take empty families. In dimension
$a'+1$ let $m_0\ge G$ be the infimum of the norms of the nonzero elements of $L$, choose
$w\in L\setminus\{0\}$ with $\gamma=\nrm w<\frac{11}{10}m_0$, and let $u=w/\gamma$ and
$\pi x=x-\langle u,x\rangle u$. For $x\in E$ and $h$ the integer nearest to
$\langle u,x\rangle/\gamma$, $\pi(x-hw)=\pi x$ and $\abs{\langle u,x-hw\rangle}\le\gamma/2$.
If $x\in L$ and $\pi x\ne0$, then $x'=x-hw\in L$ is nonzero and
$\nrm{\pi x}^2=\nrm{x'}^2-\langle u,x'\rangle^2\ge(\frac{10}{11}\gamma)^2-(\frac12\gamma)^2
\ge(\frac34G)^2$. Since $\pi(W)$ has dimension $a'$ and is spanned by $\pi(L)$, induction with
$\frac34G$ gives $\beta'_k\in\pi(L)$ and forms $\psi'_k$; lift $\beta'_k$ to $\beta''_k\in L$ with
$\abs{\langle u,\beta''_k\rangle}\le\gamma/2$. Put $\beta_0=w$, $\beta_{k+1}=\beta''_k$,
$\psi_{k+1}=\psi'_k\circ\pi$ and
$\psi_0(v)=\gamma^{-1}\bigl(\langle u,v\rangle-\sum_k\langle u,\beta''_k\rangle \psi'_k(\pi v)\bigr)$.
The values $\psi_j(\beta_k)$ are as required. For $x\in L$ the integers
$\nu_k=\psi'_k(\pi x)$ give $y=x-\sum_k\nu_k\beta''_k\in L$ with $\pi y=0$, so $y=cw$ with
$c=\langle u,y\rangle/\gamma$; and $c\in\Z$, since otherwise $y-hw$, with $h$ the integer
nearest to $c$, would be a nonzero element of $L$ of norm at most $\gamma/2<m_0$. Thus
$x=cw+\sum_k\nu_k\beta''_k$ and $\psi_0(x)=c$. With $C=2^{a'}a'!$ we have
$\abs{\psi'_k(\pi v)}\le\frac43C\nrm v/G$ and
$\abs{\psi_0(v)}\le\nrm v/\gamma+a'\frac\gamma2\cdot\frac43C\nrm v/(\gamma G)
\le(1+\frac23a'C)\nrm v/G$, both at most $2(a'+1)C\nrm v/G$.

Next we show: if $b'_0,\dots,b'_{q-1}\in\Lambda$ have $\abs{b'_k}\le\beta$ and span a real subspace
$V'$, every $l\in\Lambda$ with $\abs l\le R''$ lies in $V'$, and $G>0$ with $G+q\beta\le R''$, then
there are $p\le r$ and additive $\varphi_0,\dots,\varphi_{p-1}\colon\Z^r\to\R$, integral on
$\Lambda$ and jointly onto $\Z^p$ on $\Lambda$, vanishing at the $b'_k$, such that every
$l\in\Lambda$ at which all $\varphi_j$ vanish lies in $V'$, and
$\abs{\varphi_j(z)}\le2^rr!\,r\abs z/G$ for $z\in\Z^r$. Let $P$ be the orthogonal projection of
the Euclidean space $\R^r$ onto $V'^\perp$ and $L=P(\Lambda)$; it spans $V'^\perp$ because
$L$ contains $P$ of a positive multiple of every $e_i$. If $l\in\Lambda$ and $0<\nrm{Pl}<G$, write $l-Pl=\sum_k\xi_kb'_k$; then
$l'=l-\sum_k\fl{\xi_k}b'_k\in\Lambda$ has coordinates
$\sum_k(\xi_k-\fl{\xi_k})b'_{k,i}+(Pl)_i$ of absolute value less than $q\beta+G\le R''$, so $l'\in V'$
and $Pl=Pl'=0$, a contradiction. The first assertion with $W=V'^\perp$ gives
$\varphi_j=\psi_j\circ P$; surjectivity holds as $\sum_k\nu_k\beta_k\in L$, the kernel condition as
$Pl=0$ means $l\in V'$, and the bound follows from $\nrm{Pz}\le\nrm z\le r\abs z$ and
$2^{p}p!\le2^rr!$.

Step 5 (the forms). Apply this with $b'_k=b_k$, $V'=V$, $\beta=rR$, $R''=R'$ and
$G=R'-r^2R=72rN\cdot2^rr!\,r(2\omega(R)+1)+1$, so that $G+qrR\le R'$. An $l\in\Lambda$ at which
all $\varphi_j$ vanish lies in $V$, hence is an integral combination of the $b_k$ by Step 2. For $\abs z\le2\omega(R)+1$,
$\abs{\varphi_j(z)}\le2^rr!\,r(2\omega(R)+1)/G\le1/(72rN)=\theta$.

Step 6 (tiles). Let $\ell=\ell(R)\ge1$, $c_l=\ell e_{j_l}$, and let $\lambda_k(y)$ and $\lambda'_l(y)$
be the coordinates of $y\in\R^r$ in the basis $b_0,\dots,b_{q-1},c_0,\dots,c_{a-1}$; by the
coordinate bound, $\abs{\lambda_k(e_i)}\le B_0$ and $\abs{\lambda'_l(e_i)}\le B_0/\ell=:\theta'$.
The basis vectors have $\abs{\,\cdot\,}\le rR+\ell$. Put $d_*=r(rR+\ell)=\omega(R)$,
$n_k(z)=\fl{\lambda_k(z)}$, $m_l(z)=\fl{\lambda'_l(z)}$,
$\red z=z-\sum_kn_k(z)b_k-\sum_lm_l(z)c_l$, and let $D_*$ be the set of $z$ with $\abs z\le d_*$
and all $\lambda_k(z),\lambda'_l(z)$ in $[0,1)$. The coordinates of $\red z$ are the fractional
parts of those of $z$, and a vector whose $r$ coordinates in this basis lie in $[0,1)$ has
absolute value at most $d_*$; hence $\red z\in D_*$. Uniqueness in (a) holds because the
coordinates of $d$ and $d'$ lie in $[0,1)$ and differ by integers.
Put $B=B_0+1$, $\beta=rR$ and $\rho=\Omega(R)$; then $d_*+1+qB\beta\le\rho$ as $q\le r$, and
$d_*+\rho=\omega(R)+\Omega(R)\le R_*$ because $R=s_t\le s_{r+1}$ and $\omega,\Omega$ are increasing.

Step 7 (inner points). Let $d\in D_*$. The coordinates of $d+e_i$ are $c+s$ with $c\in[0,1)$ the
coordinate of $d$ and $s$ that of $e_i$. If $\abs s\le B_0$, then $\abs{\fl{c+s}}\le B_0<B$; if
$\abs s\le\theta'$ and $\fl{c+s}\ne0$, then $c$ lies within $\theta'$ of $0$ or $1$. Hence if $d$
is counted in (c), then $\lambda'_l(d)$ lies within $\theta'$ of an integer for some $l$.
Fix $l$ and apply \cref{lem:boundary} with $S=D_*$, $g(d)=\red(d+e_{j_l})$, $v=\lambda'_l$,
and $1/\ell$ and $\theta'$ in place of $a$ and $\theta$. Indeed $g$ maps $D_*$ into $D_*$; it is injective on
$D_*$, because $\red y$ has the fractional parts of the coordinates of $y$ and points of $D_*$ are
determined by their coordinates in $[0,1)$; $e_{j_l}=c_l/\ell$ gives
$\lambda'_l(gd)=\lambda'_l(d)+1/\ell-\fl{\lambda'_l(d)+1/\ell}$; and
$1/\ell\le\theta'\le1/8$, since $B_0\ge1$ and $\ell\ge72B_0$. Summing the resulting bounds
$3\theta'\card{D_*}\le24\theta'\card{D_*}$ over the $a\le r$ values of $l$ gives at most
$24rB_0/\ell\cdot\card{D_*}=\card{D_*}/(3N)=\eta\card{D_*}$ exceptional points.
\end{proof}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. They are declarations of batch \texttt{B0174} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}} and of two Lake projects of \cite{li2026math}. The project
\texttt{papers/P0060/lean} requires batch \texttt{B0174}, restates the main theorems and proves
the declarations named in the rows below that lie in files with paths beginning \texttt{P0060/}. The project \texttt{papers/P0060/lean-pair} requires
batch \texttt{B0038} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\revB}{8}} and proves
\texttt{pairRankStability}, which is \texttt{R0087} of that batch, the pair theorem. Part (c) of
\cref{cor:abelian-lie} rests on \texttt{pairRankStability} together with \texttt{cor\_arity} of
\texttt{papers/P0060/lean}, whose hypothesis \texttt{PairRankStability} is the same proposition.

A path such as \texttt{B0174/Statements/Main.lean} denotes the file
\path{batches/B0174/B0174/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0174}, and the names in it are relative to the namespace \texttt{B0174}. Batch
\texttt{B0174} contains, in its directories \texttt{batches/B0174/B0034},
\texttt{batches/B0174/B0038} and \texttt{batches/B0174/B0041}, unchanged copies of those files of
the batches \texttt{B0034}, \texttt{B0038} and \texttt{B0041} that its own files import directly or
indirectly. A path such as \texttt{B0034/Verify.lean} denotes the file
\path{batches/B0174/B0034/Verify.lean} of \cite{clarelab2026math} at the same commit, and the names
in it are relative to the namespace \texttt{B0034}; the same holds for paths beginning with
\texttt{B0038/} and \texttt{B0041/} and the namespaces \texttt{B0038} and \texttt{B0041}. A path such
as \texttt{P0060/Theorems.lean} denotes the file \path{papers/P0060/lean/P0060/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0060}. A path such as
\texttt{P0060Pair/Pair.lean} denotes the file \path{papers/P0060/lean-pair/P0060Pair/Pair.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0060}.

\input{leanmap}

\end{document}